\documentclass[11pt,letterpaper]{article}
\usepackage[hmargin=.88in,top=.85in,bottom=.8in,headheight=14pt,headsep=15pt,footskip=28pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,fancyhdr,xcolor,array}
\usepackage{tikz}\usetikzlibrary{arrows.meta}
\usepackage[expansion=false]{microtype}
\ifdefined\pdfgentounicode\input{glyphtounicode}\pdfgentounicode=1\fi
\definecolor{ink}{HTML}{184965}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink]{hyperref}
\hypersetup{pdftitle={Matrix completion at the Gaussian threshold},pdfauthor={Jeffery Kline}}
\makeatletter\newcommand{\inlinetable}{\def\@captype{table}}\makeatother
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}

\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition*}[lemma]{Proposition}
\theoremstyle{definition}
\theoremstyle{remark}
\newtheorem{remarkx}[lemma]{Remark}
\theoremstyle{plain}

\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\clip}{\operatorname{clip}}
\newcommand{\sdim}{\operatorname{sdim}}

\newcommand{\one}{\mathbf 1}
\newcommand{\eps}{\varepsilon}

\newcommand{\sub}[1]{\par\smallskip\noindent\textbf{#1.}\enspace}
\newcommand{\cnorm}{\mathrm{C}_n}
\newcommand{\bc}{b_{c}}

\title{\vspace{-2.15em}\bfseries Matrix completion at the Gaussian threshold}
\author{Jeffery Kline}
\date{December 23, 2026\\[3pt]\small Version 1.1.0\quad\href{https://doi.org/10.5281/zenodo.25587756}{doi:10.5281/zenodo.25587756}}
\begin{document}
\setlength{\abovedisplayskip}{8pt plus 2pt minus 3pt}
\setlength{\belowdisplayskip}{8pt plus 2pt minus 3pt}
\maketitle
\begin{abstract}
We prove that nuclear-norm minimization from uniformly sampled entries has the same limiting recovery threshold as from Gaussian measurements. Let $X=U\Sigma V^\top$ be an $n\times n$ real matrix of rank $k$, with $k/n\to a\in(0,1)$, independent uniformly random left and right singular frames $U,V$, and arbitrary positive singular values fixed in advance. Observe a uniformly random fraction $b$ of its entries, independently of $X$. If $b$ exceeds the Gaussian threshold $b_1(a)$ of Amelunxen, Lotz, McCoy and Tropp, then with probability tending to one $X$ is the unique minimizer. If $b$ is below it, then with probability tending to one $X$ is not a minimizer. We also determine the limit of the smallest operator norm of the normal part in the dual certificate equations for every $b\in(0,1)$. Below the threshold, if every positive singular value has multiplicity $o(n)$, then with probability tending to one a single completion is strictly smaller than $X$ in every orthogonally invariant norm at once.

At half rank the threshold is about $90.5\%$ of the entries, but for positive singular values sufficiently close to a known common scale, convex programs can recover $X$ from any fixed fraction above the dimension count, $75\%$. More generally, for $1/2\le a<1$ and every $b>a(2-a)$, we give a recovery procedure for positive singular values in an interval around a known common scale, of positive width depending on $a$ and $b$. A fixed number of degree-five matrix polynomial steps compute a linear term from the sample, and with probability tending to one nuclear-norm minimization with that term has $X$ as its unique solution. The procedure runs in polynomial time to any prescribed accuracy in real arithmetic.

The proofs compare a fixed number of reuses of one sampling mask with a uniformly random projection, extending Kline's comparison for Hadamard and cosine sampling, and convert approximate dual feasibility into an exact certificate by thinning. The positive results depend on Blanchi's spectral-edge theorem. Several deterministic steps of the proofs, including the certificate argument behind uniqueness, are formalized in Lean~4.
\end{abstract}

\section{Introduction}\label{sec:intro}

Candès and Recht~\cite{CR} showed that a low-rank matrix whose singular vectors are spread out can be recovered exactly from a random subset of its entries by minimizing the nuclear norm. For $n\times n$ matrices of rank $r$ and coherence $\mu$, the number of entries needed has since been brought down to the optimal order $\mu rn\log n$, by Hariri~\cite{Hariri} when $\mu r\log n=o(n)$ and by Yan, Cao, Tong, Zhang, Lu, Hu and Zhou~\cite{YCT} for all $\mu r\le n$. When the rank is proportional to $n$ these counts exceed $n^2$, and the guarantees say nothing.

For Gaussian measurements the proportional regime is understood exactly. Amelunxen, Lotz, McCoy and Tropp~\cite{ALMT} located the phase transition of nuclear-norm recovery at the statistical dimension of its descent cone, and Donoho, Gavish and Montanari~\cite{DGM} matched it to the minimax risk of matrix denoising. Universality theorems, such as that of Oymak and Tropp~\cite{OT}, carry the Gaussian threshold over to measurement matrices with independent entries; observing entries is not a measurement of that kind. Capponi and Stojnic~\cite{CS} computed exact phase transitions of nuclear-norm minimization when a block of entries is missing, a deterministic pattern rather than a random one. At proportional rank, Blanchi~\cite[Corollary~7.3]{Blanchi} proved a prediction of Vu, Chunikhina and Raich~\cite{VCR}: for random row and column spaces and observed fraction above $a(2-a)$, the local convergence rate of iterative hard thresholding is the one predicted from a MANOVA spectral edge. This is a local statement, with no uniform basin of attraction.

Whether random entries have the Gaussian threshold has been unclear. Donoho, Gavish and Montanari wrote that entrywise measurements ``yield a phase transition at a different location''~\cite[p.~12]{DGMarx}, citing the simulations of Tanner and Wei~\cite{TW}. In those simulations, at $n=80$, nuclear-norm minimization from Gaussian measurements followed the predicted curve, while from random entries it recovered lower ranks. For square matrices with $65.5\%$ of the entries observed, it recovered rank about $0.20n$, where the Gaussian threshold gives $n/4$ (our reading of~\cite[Figures~3.3 and~3.4]{TW}). Their reported tests use products of independent Gaussian matrices, which, conditional on their singular values, have independent uniformly random singular frames. For this model Theorem~\ref{thm:threshold} below gives the Gaussian threshold as the limiting threshold for exact recovery from random entries. It does not bound the gap at a given $n$; their study used a numerical solver and a relative-error tolerance, and we have not run simulations.

\sub{Model}
Fix $a\in(0,1)$ and integers $k=k_n$ with $k/n\to a$. Let $U,V\in\R^{n\times k}$ be independent uniformly random (Haar) frames, $U^\top U=V^\top V=I_k$, and let $\Sigma=\diag(\sigma_1,\dots,\sigma_k)$ be a deterministic positive diagonal matrix, which may depend on $n$. Put
\[
X=U\Sigma V^\top,\qquad S=UV^\top,\qquad B(H)=(I-UU^\top)H(I-VV^\top).
\]
The observed set $\Omega\subset[n]^2$ is independent of $(U,V)$ and is either uniform of size $m_n$ with $m_n/n^2\to b$, or contains each entry independently with probability $b$. Write $P_\Omega$ for the coordinate projection onto $\Omega$. Let $T$ have density $\sqrt{4-x^2}/\pi$ on $[0,2]$ and, for $c>0$,
\begin{equation}\label{eq:bc}
\bc(a)=a(2-a)+\min_{t\ge0}\Bigl[\frac{a(1-a)\,t^2}{c^2}+(1-a)^2\,\E(T-t)_+^2\Bigr].
\end{equation}
At $c=1$ this is the statistical dimension of the descent cone of the nuclear norm per entry, the Gaussian phase-transition threshold for nuclear-norm recovery \cite[Proposition~4.7]{ALMT}.

\begin{theorem}[Sharp threshold]\label{thm:threshold}
Fix $a,b\in(0,1)$ with $b\ne b_1(a)$.
\begin{enumerate}
\item If $b>b_1(a)$, then with probability tending to one $X$ is the unique minimizer of $\|Y\|_*$ subject to $P_\Omega Y=P_\Omega X$.
\item If $b<b_1(a)$, then with probability tending to one $X$ is not a minimizer.
\end{enumerate}
\end{theorem}
Numerically $b_1(1/2)=0.9054\ldots$ and $b_1(1/4)=0.6552\ldots$, against the dimension fractions $3/4$ and $7/16$.

\begin{theorem}[Minimum certificate norm]\label{thm:certificate}
Let $\cnorm=\min\{\|Z\|:\ BZ=Z,\ P_{\Omega^c}(S+Z)=0\}$, with $\cnorm=\infty$ if no such $Z$ exists. The function $c\mapsto\bc(a)$ is continuous and strictly decreasing from $1$ to $a(2-a)$ on $(0,\infty)$. For $a(2-a)<b<1$, $\cnorm$ converges in probability to the unique $c$ with $\bc(a)=b$; for $b\le a(2-a)$ it tends to infinity in probability.
\end{theorem}

\begin{theorem}[One competitor for every invariant norm]\label{thm:allnorms}
Suppose $b<b_1(a)$ and the largest multiplicity among $\sigma_1,\dots,\sigma_k$ is $o(n)$. With probability tending to one there is $Y\ne X$ with $P_\Omega Y=P_\Omega X$ and $\|Y\|<\|X\|$ for every orthogonally invariant norm $\|\cdot\|$ on $\R^{n\times n}$.
\end{theorem}

\begin{theorem}[Recovery at the dimension count]\label{thm:dimension}
Fix $1/2\le a<1$ and $b>a(2-a)$. There are $d=d(a,b)>0$, $\mu=\mu(a,b)>0$ and a randomized procedure, depending on $a$, $b$ and a known scale $s>0$, with the following property. For every deterministic spectrum with $\sigma_i/s\in[1-d,1+d]$ for all $i$, with probability tending to one the procedure computes from the observed entries a matrix $A$ such that $X$ is the unique minimizer of $\|Y\|_*-\langle A,Y\rangle$ subject to $P_\Omega Y=P_\Omega X$, and the objective exceeds its value at $X$ by at least $\mu\|Y-X\|_F$ on that feasible set.
Computing $A$ takes a fixed number of degree-five matrix polynomial steps, and the program can be solved to any Frobenius accuracy $\eps\in(0,1)$ with $O(n\log(n/\eps))$ singular value decompositions in real arithmetic.
Conversely, if $b<a(2-a)$, no measurable procedure recovers $X$ exactly with probability tending to one for every spectrum in a fixed interval of positive width.
\end{theorem}

\begin{corollary}[Separation]\label{cor:separation}
Let $1/2\le a<1$ and $a(2-a)<b<b_1(a)$. For distinct positive singular values sufficiently close to a common scale, with probability tending to one the procedure of Theorem~\ref{thm:dimension} recovers $X$, while one completion is strictly smaller than $X$ in every orthogonally invariant norm.
\end{corollary}

\sub{Scope}
The singular frames are random; we do not treat deterministic incoherent matrices. Random row and column spaces alone are not enough: for $a>1/2$, if the first left and right singular vectors lie along the projections of the first coordinate vector onto those spaces, then whenever entry $(1,1)$ is unobserved, lowering it decreases the nuclear norm, with directional derivative tending to $1-2a<0$. Theorem~\ref{thm:dimension} requires a known common scale, and its interval width $d(a,b)$ is not uniform as $b$ decreases to $a(2-a)$. The positive statements use Blanchi's spectral-edge theorem for compressions of tensor products of random projections \cite[Theorem~7.1]{Blanchi}; the failure statements do not. A process-separated AI audit of the part of that theorem used here, the lower edge for two factors with erased fraction below $(1-a)^2$, checked its proof through \cite[Theorem~1.1 and Propositions~2.1 and~3.1]{Blanchi} and found no error. Three sub-steps were checked only in outline, and the audit is not an expert review.

\sub{Open question}
With noise, does the estimation error of nuclear-norm completion from random entries at proportional rank have the same limit as with Gaussian measurements? The comparison of Section~\ref{sec:paths} should give the optimal value and the fit on the observed entries, as the corresponding comparison does for the LASSO under row sampling~\cite[Section~9]{Kline}. The estimation error needs control in the unobserved directions, like the LASSO coefficient risk left open there~\cite[Section~12]{Kline}.

\sub{What is new}
Before this work the sharp threshold of nuclear-norm recovery at proportional rank was known for Gaussian measurements~\cite{ALMT}. For random entries, nuclear-norm guarantees held only at rank $o(n)$; at proportional rank, Blanchi's local rate for iterative hard thresholding~\cite[Corollary~7.3]{Blanchi} applies above $a(2-a)$, without a uniform basin of attraction. The new results are these.
\begin{itemize}
\item Theorem~\ref{thm:threshold}, the principal result: for random singular frames, random entries have the Gaussian threshold $b_1(a)$.
\item Theorem~\ref{thm:certificate}: the limit of the smallest operator norm of the normal part of a dual certificate on both sides of the threshold. Its value at $c=1$ is the statistical dimension of~\cite{ALMT}; the family $b_c$ for other $c$ is new here.
\item Theorem~\ref{thm:allnorms}: below the threshold, if every positive singular value has multiplicity $o(n)$, then with probability tending to one a single completion beats $X$ in every orthogonally invariant norm at once.
\item Theorem~\ref{thm:dimension} and Corollary~\ref{cor:separation}: for $1/2\le a<1$, $b>a(2-a)$ and singular values in a fixed interval around a known common scale, a convex program with a linear term computed from the sample recovers $X$ with probability tending to one. For distinct positive singular values and $b<b_1(a)$, every orthogonally invariant norm fails there. Programs of the form $\|Y\|_*-\langle A,Y\rangle$ are known: the truncated nuclear norm of Hu, Zhang, Ye, Li and He~\cite{HZYLH} is minimized by alternating with linear terms $\Tr(LYR^\top)$ built from singular vectors of the current estimate~\cite[eq.~(6)]{WS}. Eftekhari, Yang and Wakin~\cite{EYW} instead weight the nuclear norm with prior information about the row and column spaces. What is new is a linear term computed from the sample with a proved recovery guarantee at the dimension count.
\end{itemize}
The method extends Kline's comparison for Hadamard and cosine sampling~\cite[Sections~3--4]{Kline}. There one deterministic orthogonal matrix acts on vectors through a row mask, and the expansion is in symmetric tensors; here two independent random frames act on matrices through an entry mask, and the expansion is in matrix-valued strings, with the index rules of Section~\ref{sec:paths-index} as the new counting step. The thinning of Section~\ref{sec:repair} follows the reserve repair of~\cite[Section~6]{Kline}, which develops the independent row batches of Chen, Zhang, Ji, Dong and Liu~\cite{CZJDL}; here the residual is a matrix, corrected in operator norm in one step. Hariri~\cite{Hariri} also works with one observation mask throughout, bounding trace moments on it to control a finite polynomial certificate, in the incoherent regime. Blanchi's spectral-edge theorem~\cite[Theorem~7.1]{Blanchi} supplies the spectral gap used in every positive statement. We have not found Theorems~\ref{thm:threshold}--\ref{thm:dimension} in the sources we searched, which are listed in the release's prior-art record; this is not a claim of priority beyond them.

\sub{Organization}
Section~\ref{sec:paths} compares fixed computations with one reused mask against a uniformly random projection. Section~\ref{sec:geometry} computes the Gaussian geometry, transfers it and proves Theorem~\ref{thm:certificate}. Section~\ref{sec:repair} turns approximate feasibility into exact certificates. Section~\ref{sec:threshold} proves Theorems~\ref{thm:threshold} and~\ref{thm:allnorms}, and Section~\ref{sec:dimension} proves Theorem~\ref{thm:dimension} and Corollary~\ref{cor:separation}.

\section{Fixed computations with one reused mask}\label{sec:paths}
\subsection{The comparison}\label{sec:paths-claim}

The plan of this section follows Kline's comparison for Hadamard and cosine sampling, in the sections ``Tensor evaluation and the reused mask'' and ``Fixed computations and the Haar comparison'' of~\cite[Sections~3 and~4]{Kline}. There a single deterministic orthogonal matrix acts on vectors, the random input is a mask on its rows, and the expansion is in symmetric tensors. Here two independent random frames act on matrices, the mask acts on matrix entries, and the expansion is in matrix-valued strings. All expression sizes and moment orders are fixed before $n$ grows.

There are two index types, $L$ and $R$, each of size $n$. Let $\bar U,\bar V$ be independent Haar orthogonal matrices of order $n$ whose first $k$ columns are the frames $U,V$ of Section~\ref{sec:intro}, with $k/n\to a\in(0,1)$, and let $E$ be the diagonal projection onto the first $k$ coordinates. Then
\[
 S=\bar UE\bar V^\top=UV^\top,\qquad P=\bar U(I-E)\bar U^\top=I-UU^\top,\qquad Q=\bar V(I-E)\bar V^\top=I-VV^\top,
\]
and $B(H)=PHQ$. We allow typed matrix products, transposes, scalar linear combinations, and the action of a fixed random orthogonal projection $M$ on $L$-by-$R$ matrices, acting by transpose on $R$-by-$L$ matrices. We compare two models for $M$:
\begin{itemize}
\item $M$ is a coordinate projection $P_\Omega$, with $\Omega$ a uniform subset of $m$ entries with $m/n^2\to p\in(0,1)$, or with independent Bernoulli$(p)$ entries;
\item $M$ is a uniform orthogonal projection of rank $m$ in the real $n^2$-dimensional Frobenius space.
\end{itemize}
For example $M=P_\Omega$ with $\Omega$ as in Section~\ref{sec:intro} has $p=b$. In both models $M$ is independent of $\bar U,\bar V$.

Write $|A|_2=\|A\|_F/\sqrt n$. All trace inner products of matrices carry the factor $1/n$, that is $\langle A,A'\rangle=n^{-1}\Tr(A^\top A')$. For a random norm, $o(1)$ denotes convergence to zero in probability.

\begin{proposition*}[Comparison]\label{prop:paths-comparison}
Start from $S,P,Q$ and the typed identities. Any fixed iteration built from linear combinations with fixed scalar coefficients, multiplication on either side by fixed elements of the typed deterministic algebra generated by $S,P,Q$ and the identities, $M$, transpose and singular-value clipping has the same deterministic limiting normalized Frobenius norms, in probability, in the two models for $M$.
\end{proposition*}

Clipping caps the singular values at a fixed positive constant. Products of iterates enter the proof only through approximation, and no continuity of arbitrary products in normalized Frobenius distance is needed.

\subsection{An index calculation for the random frames}\label{sec:paths-index}

In normalized traces of fixed words, write an edge from type $i$ to type $j$ as $O_iAO_j^\top$, where $O_L=\bar U$, $O_R=\bar V$, and every deterministic $A$ is bounded in operator norm, with normalized traces of compatible products converging. A \emph{vertex} is a summation label between consecutive edges, including the cyclic seam. In any product of finitely many normalized traces, partition the vertices of each type by their \emph{exact} numerical equality. The following rules apply to the expectation summed over the labels at a given partition.

\begin{lemma}[Index rules]\label{lem:paths-index}\leavevmode
\begin{enumerate}
\item Every contribution is $O(1)$. A partition joining two cycles, or crossing within a cycle, contributes $o(1)$. Crossing means an interlacing of two different classes around a cycle.
\item The leading contributions factor over separate cycles. If two positions on one cycle agree, cut there into two closed segments. In a noncrossing partition the induced exact partitions in the two segments have a common boundary label. Their leading contributions multiply, each segment normalized as a trace. After cutting at every coincidence, a segment whose vertices are all distinct contributes the limit of its normalized all-distinct sum. For a segment of at most two centered edges this is the normalized trace of its product; in general it differs from that trace by the noncrossing coincident terms, which for centered edges (normalized trace zero) first appear at four edges.
\item Bounded weights determined by the partition can be applied after this calculation. For independent standardized centered mask variables attached to pairs of vertices, any cell occurring once kills the term, and a cell occurring twice gives factor one. For a uniform subset use $p_n=m/n^2$ for standardization. The hypergeometric law on a fixed number of distinct cells tends to the independent Bernoulli law, uniformly over the finitely many patterns, and this gives the same rules at leading order.
\end{enumerate}
\end{lemma}

\begin{remarkx}[Uniform subsets]\label{rem:paths-uniform}
For a uniform subset the mask weight $\E\prod_c\xi_c^{m_c}$, where $m_c$ is the number of marks on cell $c$, is exchangeable over cells, hence constant on each exact partition. Rule~1 bounds the frame sum at each partition by $O(1)$, and there are finitely many partitions, so the differences between the hypergeometric and Bernoulli weights cost $o(1)$.
\end{remarkx}

Rule~3 treats cells occurring once or twice. For $p\ne1/2$ a standardized coordinate mask variable has third moment $\kappa=(1-2p)/\sqrt{p(1-p)}\ne0$ and fourth moment $1+\kappa^2$, which the Haar and Gaussian models lack, so cells carrying three or more marks must be excluded separately. Strings and their simple-path realizations are defined in Section~\ref{sec:paths-strings}.

\begin{lemma}[No triple marks]\label{lem:paths-triple}
In a normalized trace product of simple-path realizations of strings, any exact partition in which some marked cell carries $\ell\ge3$ marks contributes $o(1)$.
\end{lemma}

\begin{proof}
Let the $\ell$ marks share a cell. Their $L$-endpoints lie in one class $A$ and their $R$-endpoints in one class $B'$. If they lie on different trace cycles, the partition joins cycles and rule~1 gives $o(1)$. Suppose they lie on one cycle. Marked cells within one simple path are distinct, so the $\ell$ marks lie on $\ell$ different strings, whose arcs share no edge. A simple path meets each vertex class at most once, so path $i$ meets $A$ only at a point $a_i$ and $B'$ only at a point $b_i$. Hence the mark arc from $a_i$ to $b_i$ contains no other point of $A\cup B'$, and it covers exactly one gap between cyclically consecutive points of $A\cup B'$, with one end in $A$ and one in $B'$. Arcs with no common edge cover different gaps. The classes $A$ and $B'$ are distinct, since they have different types. At leading order they do not interlace, by rule~1, so each is one contiguous run and there are exactly two $A$--$B'$ gaps. Hence $\ell\le2$.
\end{proof}

Consequently every leading mask weight is $0$ or $1$, as in the Gaussian model. The constant $\kappa$ enters only through the exact identity $\xi^2=1+\kappa\xi$ for a standardized mask variable, which the standardized Haar projection also satisfies identically, since $(M-p)^2=p(1-p)+(1-2p)(M-p)$ for an orthogonal projection $M$.

\begin{remarkx}\label{rem:paths-triple-inputs}
Lemma~\ref{lem:paths-triple} is used only for trace products in which every factor is a simple-path realization. This holds in Sections~\ref{sec:paths-strings} and~\ref{sec:paths-mult}, for the variance estimate in Section~\ref{sec:paths-strings}, and in Section~\ref{sec:paths-gauss}; Section~\ref{sec:paths-clip} reduces to strings first. Rule~1 applies across the two types.
\end{remarkx}

\sub{Proof of Lemma~\ref{lem:paths-index}}
For $d$ edges and $s$ trace cycles take $2d$ half-edges. Let $\alpha$ be the matching that pairs the two half-edges meeting at each vertex, and $\beta$ the matching that pairs the two halves of each edge. For matchings $\mu,\nu$ let
\[
 \operatorname{dist}(\mu,\nu)=d-\operatorname{loops}(\mu,\nu),
\]
where $\operatorname{loops}(\mu,\nu)$ counts the components of $\mu\cup\nu$. This is the switch distance, where a switch replaces two pairs of a matching by another pairing of the same four points. Indeed each switch changes the loop count by at most one, and an alternating loop with more than two points admits a splitting switch toward the target.

For a Haar factor with $2r$ slots the integral is the orthogonal projection onto invariant tensors, and these are spanned by pair indicators~\cite[Theorem~3.1 and Proposition~3.2]{CoSn}. Here is an elementary proof, for $n\ge r$. Coordinate sign flips require each used label to occur an even number of times, and permutations identify equal patterns. On exact patterns of pairs the corresponding indicators form the identity matrix. After subtracting their linear combination, an invariant tensor vanishes on such patterns. For a label used $2h>2$ times, rotate it halfway toward an unused coordinate. The two unsplit terms have total coefficient $2^{1-h}$, and every remaining even split uses more distinct labels. Induction downward in the number of labels gives zero. Odd slot counts give zero.

The Gram matrix of the pair tensors is $n$ to the number of loops. Dividing by $n^r$ leaves the identity plus off-diagonal entries $n$ to minus the switch distance. A finite-dimensional Neumann expansion and the triangle inequality bound the entries of the inverse of the original Gram matrix by $O(n^{-r-\operatorname{dist}})$. Apply this separately to the two types.

Thus an outer pairing $\sigma$ within label classes and an inner pairing $\eta$ give a term with exponent of $n$ at most
\[
 v-s-\operatorname{dist}(\sigma,\eta)-\operatorname{dist}(\eta,\beta),
\]
where $v$ is the number of distinct typed labels. Indeed the inner index contraction gives a product of at most $\operatorname{loops}(\eta,\beta)$ ordinary traces of bounded products, with transposes permitted. We have $v\le\operatorname{loops}(\alpha,\sigma)$ and $\operatorname{dist}(\alpha,\beta)=d-s$. Since $\operatorname{loops}(\alpha,\sigma)=d-\operatorname{dist}(\alpha,\sigma)$, the exponent is at most $\operatorname{dist}(\alpha,\beta)-\operatorname{dist}(\alpha,\sigma)-\operatorname{dist}(\sigma,\eta)-\operatorname{dist}(\eta,\beta)$, which is nonpositive by the triangle inequality. Equality at exponent zero requires the vertex partition to be exactly the components of $(\alpha,\sigma)$, and $\sigma$ to lie on a shortest path between $\beta$ and $\alpha$. The condition on $\eta$ plays no role in what follows. Consider the cubic graph on the $2d$ half-edges whose edges are the pairs of $\alpha$, $\beta$ and $\sigma$. Its faces are the bicoloured loops, so its Euler characteristic is $\chi=2d-3d+s+\operatorname{loops}(\beta,\sigma)+\operatorname{loops}(\sigma,\alpha)$. The geodesic condition $\operatorname{dist}(\beta,\sigma)+\operatorname{dist}(\sigma,\alpha)=\operatorname{dist}(\beta,\alpha)$ reads $\operatorname{loops}(\beta,\sigma)+\operatorname{loops}(\sigma,\alpha)=d+s$, so $\chi=2s$. Each component of the graph contains at least one of the $s$ loops of $\alpha\cup\beta$, so there are $c\le s$ components, and $\chi\le2c$ with equality only if every component is a sphere. Hence $c=s$, so $\sigma$ joins no two cycles, and every component is a sphere; in particular no non-orientable configuration of the real orthogonal calculus survives. On each sphere the $\sigma$-pairs are chords of the disc bounded by the $\alpha\cup\beta$ face, hence noncrossing, and contracting the $\alpha$-pairs, which join adjacent half-edges at a vertex, keeps them noncrossing. Since the vertex classes are exactly the components of $\alpha\cup\sigma$, they form a noncrossing partition of the vertex positions of each cycle and join no cycles. The argument ignores types, so in particular a class of type $L$ and a class of type $R$ cannot interlace at exponent zero. This proves rule~1.

For rule~2 first impose equalities without disequalities. A single cycle with a noncrossing set of identifications has limiting normalized sum given by the product of normalized traces after splitting at the repeated vertices until none remain. To see this, remove an innermost loop with no internal repeated or constrained vertex. Its sum with its base label fixed gives a diagonal of a Haar conjugate of a bounded deterministic product. This diagonal tends uniformly to its normalized trace, in every fixed moment of the maximum deviation, by sphere concentration and a union bound. For precision one can evaluate all loops as a rooted recursion. The noncrossing quotient is a tree of directed cycles glued at vertices, obtained by successive splits. A child cycle gives a diagonal matrix to insert in the parent product. All these insertions have bounded norm, and replacing them from the leaves upward by scalar identities costs $o(1)$ in expected operator norm at each step. This avoids summing absolute values of the edge weights. The argument covers single-edge loops and disjoint trace cycles.

Pass to exact partitions by subtraction of stricter identifications. Any additional identification across two segments already joined at a vertex crosses that vertex class, unless one identifies a vertex with the common class itself, and those identifications are already counted within the separate segments. Thus noncrossing coarsenings at a specified cut correspond exactly to pairs of noncrossing coarsenings on the two cut cycles with their base classes glued. Induction, ignoring crossing terms by rule~1, gives the product assertion for exact partitions as well. Rule~3 is immediate from the independence, centering and standardization of the mask variables, with Remark~\ref{rem:paths-uniform} for a uniform subset. \qed

\subsection{Basis strings and their simple-path realizations}\label{sec:paths-strings}

On each diagonal type use the normalized centered deterministic edge, for the type $L$
\[
 P^\circ=\frac{P-(1-k/n)I}{\sqrt{(k/n)(1-k/n)}},
\]
and its counterpart $Q^\circ$ for the type $R$. The cross edge is $S/\sqrt{k/n}$, of type $L$-by-$R$, or its transpose. Together with the two identities these give the entire typed deterministic algebra. Each nonidentity edge has squared normalized norm one. A compatible product of two deterministic edges is a scalar multiple of the identity when the end types agree, plus a multiple of one centered or cross edge. All coefficients have limits.

A \emph{basis string} has a type at each end. Identities are empty strings. A nonempty string is a concatenation of deterministic nonidentity edges and letters, with no two consecutive deterministic edges. A \emph{letter} $[w]$ surrounds a cross-type string $w$ with a mark joining its two endpoints. A string consisting of one letter is a \emph{bare letter}, and the inside string $w$ of a letter must not itself be a bare letter. Transpose reverses all paths and types, leaving a cell mark on the same $L,R$ pair. Equivalently, one new $R$-facing letter is created for each $L$-to-$R$ input basis string that is not itself a bare letter. The reverse letter is its adjoint. This is a finite-depth recursive definition.

For a coordinate mask put
\[
 \xi=\frac{M-p_nI}{\sqrt{p_n(1-p_n)}},
\]
acting entrywise, using $p$ in place of $p_n$ for Bernoulli sampling. A string is \emph{realized} by expanding all letters into their insides and summing over paths with the given endpoint labels. We require \emph{all vertices in that expanded path to be distinct within each type}, including the endpoints. Multiply the random-frame edges along the path, and include one factor $\xi$ at the physical cell of every mark. The empty path is the identity. Marks are distinct intervals, nested or disjoint in edge occurrences. A fixed path has no repeated marked cell. A deterministic diagonal-type edge loses its diagonal under this convention, an error $o(1)$ in $|\cdot|_2$ by Lemma~\ref{lem:paths-index}. In all these assertions $o(1)$ for a random norm denotes convergence in probability.

\begin{lemma}[Orthonormality]\label{lem:paths-orthonormal}
The simple-path realizations of the basis strings are asymptotically orthonormal: the normalized inner product of the realizations of two basis strings tends in probability to one if the strings coincide and to zero otherwise. If a string has one deterministic gap of length two, $D,D'$, its simple-path realization differs by $o(1)$ in $|\cdot|_2$ from the realization with this gap replaced by the nonidentity part of $DD'$.
\end{lemma}

\begin{proof}
In a normalized inner product of two simple paths, every mark must find a partner on the other path at leading order, by rule~3. All common vertices occur in the same order when the paths are oriented in parallel, by noncrossing in the cyclic trace. Thus the marked endpoints, their coincidences, the corresponding intervals and the entire nested order agree. Include also the two path endpoints as anchors. The deterministic gaps between successive distinct anchors have length one in a basis string; in fact successive deterministic edges could meet only at a marked boundary. Since a nonidentity edge is determined by the types at its ends, the strings coincide. Conversely, for the same string the common anchors divide the double path into paired edges. Rule~2 gives the product of their normalized squared norms, which tends to one. An empty path is orthogonal to every nonempty one by distinctness. The variance tends to zero by applying rules~1--3 to two copies, since no leading term joins the cycles. This proves orthonormality in the limit.

The same gluing works if one deterministic gap has length two. Common anchors split the trace into separate pairs of deterministic gaps, and each gap contributes the normalized inner product of the two corresponding simple deterministic paths. To check this, sum over exact noncrossing identifications inside each gap pair. A vertex strictly inside a gap cannot agree with a vertex outside the matching gap pair, by noncrossing at its two anchors and distinctness on each path. Thus the choices factor by rule~2. For a two-edge gap $D,D'$ its simple path equals the off-diagonal part of $DD'$ up to $o(1)$ in $|\cdot|_2$, with the entire product used for unlike end types. Restrictions on the middle label remove the diagonal of $D$ or $D'$ when possible, which has vanishing operator norm. Removing the diagonal of $DD'$ on like types subtracts its scalar part up to the same error. Hence this gap may be replaced by the nonidentity part of $DD'$, in $|\cdot|_2$ for the entire string, by expanding the squared difference using the gap inner products.
\end{proof}

\subsection{Left multiplication}\label{sec:paths-mult}

\begin{lemma}[Multiplication rules]\label{lem:paths-mult}
Let $w$ be a basis string. For a deterministic edge $D$, the product $Dw$ is the concatenation unless $w$ starts with a deterministic edge $D'$, in which case $D$ and $D'$ are multiplied in the deterministic algebra. For a bare letter $y$,
\[
 y\cdot w=(\text{concatenation }yw)+\one\{w\text{ starts with }y^\top\}\,(w\text{ with that first letter removed}).
\]
These equations hold for the simple-path realizations up to $o(1)$ in $|\cdot|_2$.
\end{lemma}

The case $D,D'$ includes the scalar return term in addition to the two-edge gap of Lemma~\ref{lem:paths-orthonormal}. The following argument covers both kinds of first factor. Right multiplication follows by transposition, which reverses strings and commutes with the action of $M$.

\begin{proof}
Multiply a simple first factor $A$, either a deterministic edge or a bare letter, by a nonempty simple $w$. Terms with no shared vertex except the seam give the stated simple concatenation, with a possible two-edge gap. For the rest, classify the equalities between $A$ and $w$, and take the normalized squared norm of each class of terms. On either side of this squared norm the shared vertices appear in reverse traversal order around the seam in any leading partition. Take the outermost return, from a shared vertex $x$ on $A$ to its copy on $w$. The interior of the return cannot share any vertex with the exterior, by noncrossing, since both individual paths are simple. Nor can an interior vertex have label $x$.

No mark can extend from strictly inside this return to strictly outside it at leading order. Its partner would need the same two labels; its exterior endpoint is not at $x^*$, by simplicity of the path that carries it. A match on the other half of the squared norm is excluded by the interior label. Within the same half the mark needs a partner on the opposite path, contradicting outermost return at the exterior label. Any mark wholly in the return has a strict interior endpoint, since its types differ. It must be matched within the return, on the opposite path.

If $A$ is a bare letter, its outer mark ends at the seam, which lies strictly inside the return. Thus $x$ is the start of $A$, and its partner covers the whole return portion of $w$. That partner must be the first top letter: every mark enclosing it also starts at the first vertex of $w$, and such a mark would straddle the return or have identical endpoints as an interval, which a letter's inside excludes. The inner marks then agree in reverse by the anchor argument in the proof of Lemma~\ref{lem:paths-orthonormal}. If $A$ is deterministic there are no marks on that return, so the returning portion of $w$ is precisely one deterministic edge. This proves that every other class has vanishing squared norm in expectation. In particular a partial overlap with a proper subtree cannot contribute.

For the surviving class the whole first path is retraced in reverse, and the rest is a simple tail $w'$. The sum $X_{\mathrm{ret}}$ over this class satisfies $\E|X_{\mathrm{ret}}-c\,w'|_2^2\to0$, with $c=1$ for a bare letter, and for a deterministic edge $D$ followed by $D'$ with $c$ the limiting normalized trace of $DD'$, which is one for a basis edge followed by its transpose. Indeed the inner product with $w'$ and the squared norm have limiting expectations $c$ and $c^2$. At the base of a return, cut off the doubled segment by rule~2. Its interior cannot interact with the remaining path, its marks pair privately with weight one, and its paired deterministic edges give factor one by Lemma~\ref{lem:paths-orthonormal}. Apply the same cut to the other return if present, leaving the squared norm of $w'$. The argument also works for an empty tail, where the two returns share just the base. This proves the multiplication rules. The empty input requires no contraction.
\end{proof}

All simple-path matrices and their fixed products have bounded expectations of every fixed even normalized Schatten moment, by rule~1 applied to the expanded cyclic sums with restrictions and bounded cell weights. Therefore replacing a factor that differs by $o(1)$ in $|\cdot|_2$ is valid inside any fixed product of these expressions, by normalized Schatten interpolation and H\"older's inequality. The multiplication rules express each basis string as a polynomial in deterministic factors and bare letters up to this error, by subtracting the shorter contraction recursively. They determine all limiting trace products. In particular a single bare letter has the multiplication law of a real Gaussian matrix in the large-dimension limit, even though its entries need not be Gaussian.

Finally, $\xi$ maps a non-bare cross string $x$ to its bare letter $y=[x]$ exactly in the simple realization. The two-point identity $\xi_c^2=1+\kappa\xi_c$ gives
\[
 \xi y=x+\kappa y,\qquad \kappa=\frac{1-2p_n}{\sqrt{p_n(1-p_n)}}.
\]
Thus the action of $M$ on these orthonormal pairs is determined. No estimate of growing degree has been used. The same standardized two-point identity governs the reused row mask in~\cite[Section~4]{Kline}.

\subsection{Gaussian realization of the strings}\label{sec:paths-gauss}

Keep the deterministic typed algebra, now in its canonical bases. For every distinct bare letter $y$ introduce a separate independent matrix $\hat y$ with independent real $N(0,1/n)$ entries, transposed for its adjoint. These generators represent whole letters, including their inner labels as a name. For now ignore the operator $M$. The string rules above give the limiting joint trace calculus of these generators and the deterministic algebra.

On the abstract orthonormal strings, let the left deterministic action multiply a leading deterministic coefficient, treating a missing coefficient as the appropriate identity. For any fixed remainder starting with a letter, or empty, this is ordinary left multiplication on the typed deterministic Hilbert space, with the correct adjoint. A bare letter acts by prepending, plus removal of a leading adjoint. Its adjoint is the reverse letter, by inspection. A polynomial representing an individual string is obtained recursively from these actions on the empty string, subtracting the shorter term on a cancellation. Its vacuum vector is the named basis element.

\begin{lemma}[Gaussian trace calculus]\label{lem:paths-gauss}
The expected normalized trace of a word in the Gaussian generators and the deterministic algebra tends to the coefficient of the identity of that word under the string actions. In particular the representing Gaussian polynomials are asymptotically orthonormal and obey the string product rules in $|\cdot|_2$, and the same product polynomials in the coordinate realization have the same limiting trace moments.
\end{lemma}

\begin{proof}
Integrate the first Gaussian entry by parts against all later occurrences of that same matrix. An opposite orientation cuts the cyclic trace into two normalized traces, with the intervening factors in order. The same orientation gives one trace with a transposed segment and a factor $1/n^2$ before ordinary trace, hence $o(1)$. Products of normalized traces factor asymptotically. Indeed each Gaussian matrix has bounded operator moments by two sphere nets, and the variance of a normalized trace is $O(n^{-2})$ by the Gaussian Poincar\'e inequality and the product rule.

The same recursion computes the vacuum coefficient. Reading the string actions from right to left, an insertion that is later removed must have the intervening string return to the empty prefix, contributing its vacuum coefficient. All insertions are removed in last-in-first-out order. Deterministic products in an empty prefix contribute their scalar parts. Equivalently, expand each Gaussian action into a creation and the adjoint of a creation. Between a matched pair the exposed deterministic coefficient is projected onto the identity, and after removing the pair the exterior products concatenate. The empty Gaussian case is exactly the deterministic trace. This proves the assertion by induction.

In particular the representing Gaussian polynomials are asymptotically orthonormal and obey the string product rules in $|\cdot|_2$, by taking squared differences. The same product polynomials in the coordinate realization have the same limiting trace moments by Lemmas~\ref{lem:paths-orthonormal} and~\ref{lem:paths-mult}.
\end{proof}

\subsection{Coupling a Haar projection}\label{sec:paths-coupling}

This step follows the direct Haar query lemma of~\cite[Section~4]{Kline}, which exposes a Haar projection one new direction at a time. Here the directions are matrices in the $n^2$-dimensional Frobenius space, and the fresh Gaussian vectors are the Gaussian letters of Section~\ref{sec:paths-gauss}.

A finite list of desired strings requires only finitely many fresh Gaussian letters, closed under all inside strings. Order the distinct cross-type inputs $x$ that name these letters by depth. None is itself a bare letter. At its turn, the Gaussian realization $\hat x$ of $x$ uses only earlier letters.

\begin{lemma}[Coupling]\label{lem:paths-coupling}
A uniform rank-$m$ projection $M$ on the $n^2$-dimensional matrix space can be coupled with the Gaussian letters so that, for each such input $x$ and its fresh Gaussian letter $\hat y$,
\[
 \Bigl|\frac{M\hat x-p_n\hat x}{\sqrt{p_n(1-p_n)}}-\hat y\Bigr|_2\to0
\]
in probability. It follows algebraically from $M^2=M$ that the standardized action of $M$ on $\hat y$ is close to $\hat x+\kappa\hat y$ as well.
\end{lemma}

\begin{proof}
Expose the projection on a new unit direction $e$ by conditioning on the previously exposed invariant space. This space has orthonormal pairs $e_j,f_j$, on each of which the projection acts by
\[
 Me_j=t_je_j+\sqrt{t_j(1-t_j)}\,f_j,\qquad Mf_j=\sqrt{t_j(1-t_j)}\,e_j+(1-t_j)f_j.
\]
The remaining projection is uniform of the remaining rank by rotation invariance. Use as $e$ the normalized component of $\hat x$ perpendicular to that space. It differs from $\hat x/\sqrt n$ by $o_{\PP}(1)$ in Frobenius norm, by asymptotic orthonormality and induction. Choose $t$ with the law of the squared projected length, a ratio $t=\chi^2_d/(\chi^2_d+\chi^2_{N-d})$ of independent chi-squares with degrees $d$ and $N-d$ equal to the remaining rank and corank. Thus $t-p_n\to0$. For $f$ use a fresh independent Gaussian matrix $\hat y$ projected off the old space and $e$, normalized to Frobenius length one. Then $f-\hat y/\sqrt n$ tends to zero in Frobenius norm, by finite codimension and independence. This is the required conditional uniform direction. Complete the block by $Mf=\sqrt{t(1-t)}\,e+(1-t)f$. Auxiliary Gaussian lengths and removed coordinates reveal nothing about the unexposed projection. This constructs the usual conditional law by induction, using arbitrary unit directions on exceptional zero inputs. In particular the final projection is marginally uniform even though these Gaussian matrices are coupled to it.
\end{proof}

The standardized action on $e$ is $\frac{t-p_n}{\sqrt{p_n(1-p_n)}}e+\sqrt{\frac{t(1-t)}{p_n(1-p_n)}}\,f$, which is close to $f$, and hence to $\hat y/\sqrt n$, because $t-p_n\to0$. The inputs to $M$ are always combinations of planned basis strings, with a non-bare input giving a new letter and a bare input $\hat y$ giving $\hat x+\kappa\hat y$, so a finite list closed under inside strings suffices.

\subsection{Passing to clipped iterations}\label{sec:paths-clip}

For any fixed linear combination of basis strings, the empirical singular-value distribution has the same compactly supported deterministic limit in the two realizations. This follows from the even trace moments above and the bounded support of the limit of the Gaussian polynomial, by the sphere-net bound. Moment convergence includes every fixed tail moment, via higher powers. Thus applying the singular-value function $x\mapsto\min(x,c)$ to this combination can be approximated arbitrarily well in $|\cdot|_2$, in probability, by an odd polynomial on the singular values. To do so, approximate the odd extension uniformly on a fixed compact interval strictly containing the limit support. For each fixed polynomial the remaining mean squared error outside that interval tends to zero by the moment bounds. The polynomial is a linear combination of products $A(A^\top A)^j$, and hence reduces to the same finite linear combination of strings in both models.

\sub{Proof of Proposition~\ref{prop:paths-comparison}}
Inductively approximate the actual iterates to any fixed tolerance by common string coefficients. The orthogonal projection $M$, multiplication on either side by a deterministic contraction, and clipping, which is the metric projection onto an operator-norm ball, are all $1$-Lipschitz in $|\cdot|_2$. Errors through a fixed number of linear combinations cost bounded factors. Apply polynomial approximation only to the finite string proxy. Enlarging a finite list in the coupling is harmless, by planning the approximants first. In particular the actual normalized Frobenius norms agree up to $o_{\PP}(1)$, in the sense of convergence to the same constant, since the proxy limits are Cauchy as the tolerances decrease. No control in operator norm of the errors made in the coupling is assumed. \qed

\begin{remarkx}[Polynomial iterations with one reused mask]\label{rem:paths-polynomial}
A useful variant concerns fixed polynomial iterations on the coordinate side. Reduce each expression directly by the multiplication and mask rules, using the bounded normalized moments of all fixed expressions from Lemma~\ref{lem:paths-index}. Thus the simple-path reductions are also valid for those iterations, including repeated use of the same mask. In the applications it suffices to approximate clipped iterations by polynomial ones on the coordinate side only.
\end{remarkx}

\section{Gaussian geometry and the certificate norm}\label{sec:geometry}

Throughout this section $N=n^2$, $q=(1-a)^2$, and $T$ has the quarter-circle density $\sqrt{4-x^2}/\pi$ on $[0,2]$. We write $M$ for an orthogonal projection on $\R^{n\times n}$ that retains the erasures. In the coordinate model $M=P_{\Omega^c}$. In the comparison model $M$ is a uniformly random orthogonal projection of the same rank fraction, independent of $(U,V)$. Write $\|\cdot\|$ for the operator norm, $\|\cdot\|_F$ for the Frobenius norm, $\|\cdot\|_*$ for the nuclear norm, and
\[
|H|_2=\|H\|_F/\sqrt n .
\]
For $c>0$ let
\[
D_c=\{Z:\ BZ=Z,\ \|Z\|\le c\},\qquad K_c=\operatorname{cone}(S+D_c).
\]
Thus $\cnorm\le c$ exactly when $0\in M(S+D_c)$ with $M=P_{\Omega^c}$, and $\cnorm>c$ exactly when $M(S+Z)\ne0$ for every $Z\in D_c$.

\subsection{The function \texorpdfstring{$b_c$}{b\_c}}\label{lem:geom-sec-bc}

Put
\[
\phi_c(t)=\frac{a(1-a)\,t^2}{c^2}+q\,\E(T-t)_+^2,\qquad t\ge0,
\]
so that $\bc=a(2-a)+\min_{t\ge0}\phi_c(t)$ by~\eqref{eq:bc}.

\begin{lemma}\label{lem:geom-bc}
For each $c>0$ the function $\phi_c$ has a unique minimizer $t_c$, and $0<t_c\le2$. The map $c\mapsto\bc$ is continuous and strictly decreasing on $(0,\infty)$. It tends to $1$ as $c\downarrow0$ and to $a(2-a)$ as $c\to\infty$.
\end{lemma}

\begin{proof}
The right derivative of $\phi_c$ at zero is $-2q\,\E T<0$, so every minimizer is positive. The first term of $\phi_c$ is strictly convex and the second is convex, so the minimizer is unique. For $t\ge2$ the second term vanishes and the first increases, so $t_c\le2$. Thus the minimizer is bounded locally uniformly in $c$, and $\bc-a(2-a)$ is the minimum over the compact interval $[0,2]$ of a function jointly continuous in $(c,t)$. Hence $c\mapsto\bc$ is continuous. If $c<c'$, then, since $t_c>0$,
\[
\bc-a(2-a)=\phi_c(t_c)>\phi_{c'}(t_c)\ge\phi_{c'}(t_{c'})=b_{c'}-a(2-a),
\]
so the map is strictly decreasing. As $c\to\infty$, $\phi_c(2)=4a(1-a)/c^2\to0$, so $\bc\to a(2-a)$. As $c\downarrow0$, fix $\delta>0$. For $t\ge\delta$ the first term is at least $a(1-a)\delta^2/c^2$, and for $t<\delta$ the second is at least $q\,\E(T-\delta)_+^2$. Since also $\phi_c(0)=q\,\E T^2=q$, the minimum tends to $q$ as $c\downarrow0$ and then $\delta\downarrow0$. Hence $\bc\to a(2-a)+(1-a)^2=1$.
\end{proof}

\subsection{Geometry in the Gaussian model}\label{lem:geom-sec-gauss}

The cone $K_c$ is closed, by compactness of $S+D_c$ and its separation from zero; indeed $\langle S,S+Z\rangle=\|S\|_F^2=k$ for every $Z\in D_c$. We use polar cones with nonpositive pairing, $K^\circ=\{W:\langle W,x\rangle\le0\text{ for all }x\in K\}$, and the ordinary trace pairing $\langle A,H\rangle=\Tr(A^\top H)$. Distances in this subsection are in the unnormalized Frobenius metric. The statistical dimension of a closed convex cone $K$ is $\sdim(K)=\E\|\Pi_K(Y)\|_F^2=\E\operatorname{dist}^2(Y,K^\circ)$ for a standard Gaussian matrix $Y$~\cite{ALMT}. By orthogonal cone decomposition $\sdim(K)+\sdim(K^\circ)=N$.

\begin{lemma}\label{lem:geom-dist}
For every $n\times n$ matrix $Y$,
\[
\operatorname{dist}^2(Y,K_c)=\min_{s\ge0}\Bigl[\|(I-B)Y-sS\|_F^2+\sum_i\bigl(\sigma_i(BY)-cs\bigr)_+^2\Bigr].
\]
\end{lemma}

\begin{proof}
A point of $K_c$ is $sS+W$ with $s\ge0$, $BW=W$ and $\|W\|\le cs$. Since $BS=0$, the matrix $S$ lies in the range of $I-B$, so the squared distance from $Y$ splits as $\|(I-B)Y-sS\|_F^2+\|BY-W\|_F^2$. Minimizing the second term over the operator ball of radius $cs$ in the range of $B$ clips the singular values of $BY$ at $cs$, and leaves $\sum_i(\sigma_i(BY)-cs)_+^2$.
\end{proof}

\begin{lemma}\label{lem:geom-sdim}
As $n\to\infty$, $\sdim(K_c)/N\to1-\bc$ and $\sdim(K_c^\circ)/N\to\bc$.
\end{lemma}

\begin{proof}
Let $Y$ be an $n\times n$ standard Gaussian matrix, independent of $(U,V)$. Divide the expression of Lemma~\ref{lem:geom-dist} by $N$ and put $t=cs/\sqrt{n-k}$. The first term is
\[
\frac{\|(I-B)Y\|_F^2}{N}-\frac{2s\langle(I-B)Y,S\rangle}{N}+\frac{s^2k}{N}.
\]
The range of $I-B$ has dimension $N-(n-k)^2$, so the first part tends to $a(2-a)$. The last part is $t^2k(n-k)/(c^2N)\to a(1-a)t^2/c^2$. The linear cross term vanishes, since $\langle Y,S\rangle$ is Gaussian of variance $k$ and $s=O(\sqrt n)$ for bounded $t$. The nonzero block of $BY$ is a square Gaussian matrix of order $n-k$. By the usual Gaussian singular value law, the empirical law of $\sigma_i(BY)/\sqrt{n-k}$ tends to the law of $T$; the same limit follows from the Wick recursion of Section~\ref{sec:paths}. Hence the second term tends to $q\,\E(T-t)_+^2$. These limits hold uniformly on compact $t$ intervals in probability, by equicontinuity and bounded empirical second moments in probability. Minimizers are tight by the first term, comparing with $t=0$. Hence $\operatorname{dist}^2(Y,K_c)/N\to\bc$ in probability. Since $0\in K_c$, the ratio is bounded by $\|Y\|_F^2/N$, which gives uniform integrability. Thus $\sdim(K_c^\circ)/N=\E\operatorname{dist}^2(Y,K_c)/N\to\bc$, and $\sdim(K_c)/N\to1-\bc$ by orthogonal cone decomposition.
\end{proof}

This computes the deformed threshold without an interchange of minimum and expectation. At $c=1$ the cone $K_1$ is the normal cone of the nuclear norm at $X$, its polar $K_1^\circ$ is the closure of the descent cone, and the limit is the formula of Amelunxen, Lotz, McCoy and Tropp~\cite[Proposition~4.7, equation~(4.8)]{ALMT}.

\begin{lemma}\label{lem:geom-haar}
Let $M$ be a uniformly random orthogonal projection of rank $m$ on $\R^{n\times n}$, independent of $(U,V)$, with $m/N\to1-b$.
\begin{enumerate}
\item If $b<\bc$, then there is a constant $\gamma>0$ such that, with probability tending to one,
\[
\inf_{Z\in D_c}|M(S+Z)|_2\ge\gamma.
\]
\item If $b>\bc$, then with probability tending to one $0\in M(S+D_c)$.
\end{enumerate}
\end{lemma}

\begin{proof}
The orientation of $S$ and $B$ can be fixed for this argument, because the random projection is uniform in the full matrix space and independent of $(U,V)$.

(1) The unit section of $K_c$ has Gaussian width at most the square root of $\sdim(K_c)$, by projection and Jensen's inequality. Represent $M$ as the projection onto the row space of a standard Gaussian $m\times N$ map $A$. Gordon's inequality~\cite[Theorem~3.2]{CRPW} and Gaussian Lipschitz concentration imply that, with high probability, the least value of $\|Ax\|_F$ on this unit section is at least a positive constant times $\sqrt N$. Here we use that $m/N$ exceeds $1-\bc=\lim\sdim(K_c)/N$ strictly, by Lemma~\ref{lem:geom-sdim}. The full operator norm of $A$ is $O(\sqrt N)$ by nets. Projecting onto its row space therefore gives a fixed positive gain on $K_c$: $\|Mx\|_F\ge\gamma'\|x\|_F$ for $x\in K_c$, with a fixed $\gamma'>0$. Finally $\|S+Z\|_F\ge\|S\|_F=\sqrt k$ for $Z\in D_c$, since $S$ is orthogonal to $Z$, and $k/n\to a>0$.

(2) Apply the same argument to $K_c^\circ$ and the projection $I-M$, whose rank fraction tends to $b>\bc=\lim\sdim(K_c^\circ)/N$. It shows that $I-M$ has no kernel on $K_c^\circ\setminus\{0\}$, so the range of $M$ meets $K_c^\circ$ only at zero. This implies $0\in M(S+D_c)$. Otherwise strict separation of zero from this compact convex image gives $w$ with $\langle w,M(S+Z)\rangle<0$ for every $Z\in D_c$. Then $Mw$ lies in the range of $M$, it is nonzero, and $\langle Mw,S+Z\rangle<0$ for every $Z\in D_c$, so $Mw\in K_c^\circ$, a contradiction.
\end{proof}

\subsection{A finite iteration transfers the distance}\label{lem:geom-sec-iter}

In this subsection we use the normalized trace inner product $\Tr(A^\top H)/n$, whose norm is $|\cdot|_2$. Consider the minimization of
\[
f(Z)=\tfrac12|M(S+Z)|_2^2,\qquad Z\in D_c .
\]
Starting from $Z_0=0$, iterate
\begin{equation}\label{lem:geom-eq-iter}
Z_{j+1}=\clip_c\bigl[B\bigl(Z_j-M(S+Z_j)\bigr)\bigr],
\end{equation}
where $\clip_c$ replaces every singular value $x$ by $\min(x,c)$. Projection onto $D_c$ in $|\cdot|_2$ is exactly this composition of $B$ and clipping, so~\eqref{lem:geom-eq-iter} is projected gradient descent with unit step.

\begin{lemma}\label{lem:geom-rate}
For every orthogonal projection $M$ and every $j\ge1$,
\[
f(Z_j)-\min_{D_c}f\le\frac{c^2}{2j}.
\]
\end{lemma}

\begin{proof}
The gradient of $f$ is $M(S+Z)$, which is $1$-Lipschitz in $|\cdot|_2$. Let $Z^*$ be a minimizer. The projection inequality and smoothness give
\[
f(Z_{i+1})-f(Z^*)\le\tfrac12\bigl(|Z_i-Z^*|_2^2-|Z_{i+1}-Z^*|_2^2\bigr),
\]
and $f(Z_i)$ is nonincreasing in $i$. Summing over $i<j$ gives $j\,(f(Z_j)-f(Z^*))\le|Z^*|_2^2/2\le c^2/2$, since $|Z^*|_2^2\le\|Z^*\|^2$.
\end{proof}

The bound is uniform over dimensions and masks.

\begin{lemma}\label{lem:geom-transfer}
Fix $c>0$ and $b\in(0,1)$. For the coordinate projection $M=P_{\Omega^c}$, in either of the two sampling models of Section~\ref{sec:intro}, and for the uniformly random projection of Lemma~\ref{lem:geom-haar}, the minimum $\min_{D_c}f$ converges in probability to the same deterministic constant $f_\infty(c,b)$. If $b<\bc$, then $f_\infty(c,b)>0$, and $\cnorm>c$ with probability tending to one. If $b>\bc$, then $f_\infty(c,b)=0$.
\end{lemma}

\begin{proof}
Section~\ref{sec:paths} shows the following. For a fixed iteration built from linear combinations with fixed scalar coefficients, the fixed multipliers $S$, $I-UU^\top$, $I-VV^\top$, the mask, transposes and singular-value clipping at a fixed level, every normalized Frobenius norm has the same deterministic limit in probability for the coordinate projection, uniform or Bernoulli, and for a uniformly random projection of the same limiting rank fraction, independent of the frames. The iterate $Z_j$ is such an iteration, so for each fixed $j$ the value $f(Z_j)$ has the same deterministic limit $\varphi_j$ in the two models. Since $f(Z_j)$ is nonincreasing in $j$, so is $\varphi_j$; let $f_\infty$ be its limit. By Lemma~\ref{lem:geom-rate}, in either model
\[
f(Z_j)-\frac{c^2}{2j}\le\min_{D_c}f\le f(Z_j).
\]
Sending $j$ to infinity after the dimension limit shows that $\min_{D_c}f\to f_\infty$ in probability in both models. In the random-projection model, Lemma~\ref{lem:geom-haar} gives $f_\infty\ge\gamma^2/2>0$ if $b<\bc$, and $f_\infty=0$ if $b>\bc$. In particular, for $b<\bc$ the coordinate minimum stays separated from zero, so no $Z\in D_c$ satisfies $P_{\Omega^c}(S+Z)=0$, and $\cnorm>c$ with probability tending to one.
\end{proof}

For $b>\bc$ the coordinate minimum tends to zero. That fact alone does not establish feasibility, which is the subject of the next subsection.

\subsection{Exact feasibility with strict slack}\label{lem:geom-sec-exact}

We use the repair of Section~\ref{sec:repair}, which we restate in words. Let $M_0$ erase entries independently with a fixed probability $p_0\in(0,q)$, independently of $(U,V)$, and let $R$ restrict to the erased set, so $R^\top R=M_0$. Suppose that for every arbitrarily small fixed $\eta>0$ a fixed polynomial computation produces a normal matrix $Z=BZ$ with, with probability tending to one,
\[
\|Z\|\le c',\qquad|M_0(S+Z)|_2\le\eta,
\]
where $c'$ is fixed independently of $\eta$. Here a polynomial computation uses linear combinations, $S$, $B$, $M_0$ (possibly reused) and odd singular-value polynomials, that is, finite sums of $W(W^\top W)^j$, with fixed coefficients. Suppose also that $RBR^\top$ has smallest eigenvalue at least a fixed $g>0$ with probability tending to one. Then for every fixed $\theta\in(0,1)$ and $\eps>0$, after each erasure is retained independently with probability $\theta$, with probability tending to one there is a normal $Z'$ with $\|Z'\|<c'+\eps$ such that $S+Z'$ vanishes on the retained erasures. The final erasure set is Bernoulli of rate $\theta p_0$.

\begin{lemma}\label{lem:geom-gap}
Fix $p\in(0,q)$. Let the erased set be either Bernoulli of rate $p$, or uniform of a size $m'$ with $m'/N\to p$, independent of $(U,V)$, and let $R$ restrict to it. Then there is a fixed $g>0$ such that $RBR^\top$ has smallest eigenvalue at least $g$ with probability tending to one.
\end{lemma}

\begin{proof}
On $\R^{n\times n}=\R^n\otimes\R^n$ the operator $B$ is $(I-UU^\top)\otimes(I-VV^\top)$, the tensor product of two independent uniformly random projections of rank $n-k$ in dimension $n$, and $RBR^\top$ is its principal submatrix on the erased cells. Blanchi~\cite[Theorem~7.1]{Blanchi} treats $B=P_d\otimes\cdots\otimes P_1$ for a fixed $d\ge2$ and independent real Haar projections $P_j$ of ranks $k_j$ in dimensions $m_j$, with $N=\prod_j m_j\to\infty$, $\min_j m_j\ge N^{\gamma}$ for some $\gamma>0$ and $k_j/m_j\to\alpha_j\in(0,1)$. Put $q=\prod_j\alpha_j$ and let $S$ be a uniformly random set of $\lfloor p'N\rfloor$ coordinates, $0<p'<1$. Almost surely the least and greatest nontrivial eigenvalues of the compression $B_S$ converge to $b_\mp(p',q)$, where $b_\pm(p',q)=\bigl(\sqrt{q(1-p')}\pm\sqrt{p'(1-q)}\bigr)^2$, and for $p'\ne q$ the multiplicity of the eigenvalue zero is eventually $(|S|-\prod_j k_j)_+$. Here $d=2$, $m_1=m_2=n$ and $k_1=k_2=n-k$, so $q=(1-a)^2$; for $p'<q$ the compression has no zero eigenvalue and its smallest eigenvalue tends to $b_-(p',q)>0$.
Apply the result at a fixed density $p'$ strictly between $p$ and $q$. By binomial concentration the erased set is contained, with probability tending to one, in a uniform set of density $p'$ under a common uniform order, and Cauchy interlacing shows that the smallest eigenvalue of a principal submatrix is at least that of any principal submatrix containing it.
\end{proof}

Blanchi's theorem is an external dependency of the upper bounds in this paper. No growing-order comparison or hard-edge limit at $p=q$ is required.

\begin{lemma}\label{lem:geom-poly}
Fix $0<c_0<c'$ and $b_0$ with $b_0>b_{c_0}$, and let $M_0$ erase entries independently at rate $p_0=1-b_0$. For every fixed $\eta>0$ there is a fixed polynomial computation, in the sense of the restatement above, producing a normal matrix $\tilde Z=B\tilde Z$ with $\|\tilde Z\|\le c'$ and $|M_0(S+\tilde Z)|_2\le\eta$ with probability tending to one.
\end{lemma}

\begin{proof}
Since $b_0>b_{c_0}$, Lemmas~\ref{lem:geom-transfer} and~\ref{lem:geom-rate} give a fixed $j$ for which the $c_0$-clipped iterates~\eqref{lem:geom-eq-iter} with mask $M_0$ satisfy $|M_0(S+Z_j)|_2\le\eta/2$ with probability tending to one.

Replace each clip by an odd polynomial, in chronological order. Given all earlier fixed polynomials, the next pre-clip matrix has operator norm bounded by some fixed constant with probability tending to one, uniformly in frames and mask, by the uniform polynomial bounds of Section~\ref{sec:repair}. Approximate the clipping function, extended oddly, uniformly on that interval to accuracy $\eps$ by a fixed odd polynomial. On the good event the resulting error at this step is at most $\eps$ in operator norm, hence also in $|\cdot|_2$. The exact step, as a function of its input, is nonexpansive in $|\cdot|_2$, because its linear part before clipping is $B(I-M_0)$ and clipping is a metric projection. Hence the accumulated normalized error is at most $j\eps$. The last polynomial output has operator norm at most $c_0+\eps$, because it approximates a clip at its own actual input. Every polynomial preserves the normal space, since it has no constant term and acts on singular values. Take $j\eps<\eta/2$ and $\eps<c'-c_0$. Then $\tilde Z$, the last polynomial output, has $\|\tilde Z\|\le c'$ and $|M_0(S+\tilde Z)|_2\le\eta/2+j\eps\le\eta$. The cap $c'$ is fixed independently of $\eta$.
\end{proof}

\begin{lemma}\label{lem:geom-exact}
Fix $c>0$ and suppose $b>\bc$. Then $\cnorm<c$ with probability tending to one, in either sampling model, and also for any sequence of sampling fractions converging to $b$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:geom-bc}, select $c_0<c$ close enough to $c$ and $b_0<b$ close enough to $b$ that $b_0>b_{c_0}$. Use an initial Bernoulli erasure mask $M_0$ of rate $p_0=1-b_0$. Since $b_0>b_{c_0}>a(2-a)=1-q$, we have $0<p_0<q$. Take a fixed cap $c'$ strictly between $c_0$ and $c$. Lemma~\ref{lem:geom-poly} supplies, for each fixed $\eta>0$, the polynomial computation required by the repair of Section~\ref{sec:repair}, with $c'$ fixed independently of $\eta$. Lemma~\ref{lem:geom-gap} at $p=p_0$ supplies the gap $g$; for the initial mask only this fixed positive gap of $RBR^\top$ is used.

Choose $\theta$ so that the retained erasure density $\theta p_0$ lies strictly between $1-b$ and $p_0$. Apply the repair with $\eps=c-c'$. It gives, with probability tending to one, a normal $Z'$ with $\|Z'\|<c$ such that $S+Z'$ vanishes on the retained erasures, a Bernoulli set of rate $\theta p_0$. (With target cap one, as in Section~\ref{sec:repair}, the final Markov step is taken at $1-c'$; here it is taken at $c-c'$, and only $c'<c$ is needed, with all operator ball radii fixed and finite.)

The actual erasures, uniform or Bernoulli, can be coupled by inclusion into the retained set with probability tending to one. Give each cell a uniform label $u$, independent of everything else, and let $M_0=\{u<p_0\}$ and the retained set be $\{u<\theta p_0\}$; given $M_0$, the retained set is an independent $\theta$-thinning. Take as actual erasures $\{u<1-b\}$ in the Bernoulli model, or the $n^2-m_n$ cells with the smallest labels in the uniform model. Their fraction tends to $1-b<\theta p_0$, so they lie inside the retained set with probability tending to one. A certificate still vanishes on every smaller set of erasures, so $P_{\Omega^c}(S+Z')=0$ and $\cnorm\le\|Z'\|<c$. The same comparison applies to any sequence of sampling fractions converging to $b$.
\end{proof}

The coupling of counts by a common uniform order follows the transfer between uniform and Bernoulli counts in~\cite{Kline}, Section ``Basis pursuit: the criterion and its converse''.

\subsection{\texorpdfstring{Proof of Theorem~\ref{thm:certificate}}{Proof of Theorem 2}}\label{lem:geom-sec-proof}

\begin{proof}[Proof of Theorem~\ref{thm:certificate}]
The properties of $c\mapsto\bc$ are Lemma~\ref{lem:geom-bc}. Fix $c>0$. If $b<\bc$, then $\cnorm>c$ with probability tending to one by Lemma~\ref{lem:geom-transfer}. The lower claim also transfers by inclusion, with strict slack if needed, to any sequence of sampling fractions converging to $b$. If $b>\bc$, then $\cnorm<c$ with probability tending to one by Lemma~\ref{lem:geom-exact}.

Let $a(2-a)<b<1$. By Lemma~\ref{lem:geom-bc} there is a unique $c_*>0$ with $b_{c_*}=b$. For $c>c_*$ we have $\bc<b$, so $\cnorm<c$ with probability tending to one. For $0<c<c_*$ we have $\bc>b$, so $\cnorm>c$ with probability tending to one. Hence $\cnorm\to c_*$ in probability.

Let $b\le a(2-a)$. For every $c>0$, Lemma~\ref{lem:geom-bc} gives $\bc>a(2-a)\ge b$, so $\cnorm>c$ with probability tending to one. Hence $\cnorm\to\infty$ in probability. This covers the case $b<a(2-a)$ of the theorem, and also $b=a(2-a)$.
\end{proof}

Both conclusions hold within the two sampling models of Section~\ref{sec:intro}, for uniformly random singular frames and every positive diagonal $\Sigma$; the certificate norm does not depend on $\Sigma$.

\section{Exact certificates by thinning}\label{sec:repair}
\subsection{Setting and claim}\label{sec:repair-claim}

This section follows the reserve repair of~\cite[Section~6]{Kline} in two respects: an interpolation map is defined on a spectral-gap event, and the residual of an approximate solution is corrected using independent randomness drawn after that solution. The differences are these. There the frame is one deterministic orthogonal matrix, the residual is a vector, and it is corrected coordinatewise through geometrically smaller reserve batches. Here there are two independent random frames, the residual is a matrix, and it is corrected in operator norm in a single thinning step, controlled by a Gaussian matrix series. The proof uses independent thinning by a fixed amount and avoids a largest-singular-value universality theorem for nonlinear iterates.

Use the frames $\bar U,\bar V$ of Section~\ref{sec:paths}. Let $O$ be an independent Haar orthogonal matrix of order $k$. Replacing $U$ by $UO$, that is multiplying the first $k$ columns of $\bar U$ by $O$, preserves the joint model, and it leaves the complementary projections $P,Q$ unchanged. Thus we may write
\[
 S=UOV^\top,
\]
with $O$ inserted in the nonzero block of the polar signal. Let $B$ be the orthogonal projection $H\mapsto PHQ$ on matrix space. The mask erases independent entries with fixed probability $p_0\in(0,(1-a)^2)$, independently of these variables. Write $I$ for the erased set, $M=P_I$ for the coordinate projection onto it, and $R$ for the restriction to $I$, so that $R^\top R=M$. Write $|A|_2=\|A\|_F/\sqrt n$. We call a matrix $Z$ with $BZ=Z$ \emph{normal}.

\sub{Hypotheses} Suppose that for every arbitrarily small fixed $\eta>0$ one can choose a fixed polynomial computation producing a normal matrix $Z$ which, with probability tending to one, satisfies
\[
 \|Z\|\le c<\infty,\qquad |r|_2\le\eta,\qquad r=M(S+Z).
\]
Here $c$ is fixed independently of $\eta$. The computation uses linear combinations, $S$, $B$, $M$ and odd singular-value polynomials, that is finite sums of $A(A^\top A)^j$, with fixed coefficients. In particular $r$ is an odd polynomial in $O$. The same $M$ may be reused. The index rules of Section~\ref{sec:paths} are equivariant under independent row and column permutations, with $M$ permuted as well. The zero-filled $r$ is supported in $I$. The estimates of this section use only that $r$ is such a polynomial in inputs that are odd linear images of $O$ with bounded norms and this equivariance; they do not use normality of $Z$. Section~\ref{sec:dimension} applies them with $X$ as a further input.

Suppose further that $G=RBR^\top$ has minimum eigenvalue at least $g>0$ with probability tending to one.

\begin{proposition*}[Thinning]\label{prop:repair-thinning}
Under these hypotheses fix $\theta\in(0,1)$, and retain each erasure independently with probability $\theta$. For every fixed $\eps>0$, with probability tending to one there is a normal $Z'$ with $\|Z'\|<c+\eps$ such that $S+Z'$ vanishes on the retained erasures. The final mask has independent erasure rate $\theta p_0$.
\end{proposition*}

The proof first fixes $\eta$ and finally takes $\eta$ arbitrarily small. Constants in error terms tending to zero with $n$ may depend on the entire chosen polynomial computation. Constants multiplying the limiting $\eta$ may not.

\subsection{Uniform polynomial bounds}\label{sec:repair-bounds}

Write $\E_O$ for expectation over $O$ conditional on the full frames and the mask. All bounds in this subsection are uniform in those frames and in the particular binary mask. For the outer frames use the Frobenius metric, and for maps between matrix spaces use the Euclidean operator norm unless specified otherwise.

\begin{lemma}[Moments of odd outputs]\label{lem:repair-moments}
Every fixed intermediate odd matrix of the computation has bounded moments of each fixed order of its operator norm. Its ambient derivative in $O$, as a map between Frobenius spaces, has bounded moments of its operator norm. Each such matrix has operator norm bounded by a fixed constant outside an exponentially unlikely event. In particular
\begin{equation}\label{eq:repair-entry}
 \E_O\max_i|r_i|^s=O_s\bigl((\log n/n)^{s/2}\bigr),\qquad \E_Or_i^2\le C/n,
\end{equation}
for each fixed $s>0$ in the first bound.
\end{lemma}

\begin{proof}
The matrix $S$ has norm one and is a linear isometric function of $O$. All the fixed linear maps $M$ and $B$ have Euclidean norm at most one. Matrix polynomial steps have Frobenius Lipschitz bounds on bounded operator balls, by telescoping. Inductively truncate each preceding output to a sufficiently large fixed operator ball by metric projection, which is $1$-Lipschitz in Frobenius distance. The next matrix computed in this way is uniformly Lipschitz in $O$. For unit vectors $x,y$ apply~\cite[Theorem~5.17]{Meckes} on each component of the orthogonal group to the scalar $x^\top Ay$, where $A$ is that matrix. Its mean on each component is exponentially small. Indeed the original polynomial is odd, so its mean over the full orthogonal group is zero by the symmetry $O\mapsto-O$, and all its monomials have the same expectation on both components, by flipping an unused row of $O$ when the degree is less than $k$. Truncation changes only an exponentially small event, and all untruncated magnitudes are at worst polynomial in $n$ by Frobenius estimates. Two $1/4$-nets of size at most $9^n$ and concentration at a sufficiently large fixed constant give the next exponentially good bound. Differentiating the untruncated operations now gives the derivative claim. All bounds on each component are uniform. The first bound in~\eqref{eq:repair-entry} follows by the same Lipschitz truncation, scalar tails and a union bound over the cells. For the second bound use the single scalar without the union bound.
\end{proof}

For a fixed unit tangent direction in the two outer frames, the directional derivative of each odd output has the same moment bounds, including the scalar second moment $O(1/n)$. To see this, augment the computation by its differentiated operations. The derivative of $S$ is a bounded linear image of $O$, and that of $B$ is a sum of bounded left and right multipliers. All these bounds are uniform in the direction. Differentiation preserves oddness. The preceding induction applies unchanged to the finite augmented computation, which allows any fixed odd products with transposes of earlier matrices.

\subsection{From average to uniform conditional cell variances}\label{sec:repair-cells}

Put $w_i=n\E_Or_i^2$. These numbers are bounded by~\eqref{eq:repair-entry}. As functions of the two frames with $M$ fixed, they have a bounded Lipschitz constant on each pair of components: differentiate $w_i$ and apply the Cauchy--Schwarz inequality, using~\eqref{eq:repair-entry} and its directional version. A tangent bound suffices for geodesic concentration; alternatively use the fixed metric comparison on each component. The component means coincide, since a sign flip of any complementary column changes the component without changing $S,P,Q$. By Haar concentration and a union bound,
\[
 \max_i\bigl|w_i-\E_{\bar U,\bar V}w_i\bigr|\to0\quad\text{in probability}.
\]
In this formula the mask is still fixed inside the frame average. A dimension-independent argument controls its randomness.

\begin{lemma}[Symmetric bounded polynomials]\label{lem:repair-polyfact}
Let $f$ be a real multilinear polynomial of fixed degree $D$ in independent Bernoulli$(p_0)$ bits, bounded in absolute value by $C$ on the entire cube, and invariant under a permutation group in which every orbit of variables has size at least $h$. Then $\operatorname{Var}f=O_{C,D,p_0}(1/h)$.
\end{lemma}

\begin{proof}
Expand about $p_0$ in standardized variables. The multilinear extension has the same bound on a fixed symmetric box about zero in those variables. For each homogeneous part, interpolation on a fixed line segment in the box bounds its supremum on the unit cube by a constant depending only on the stated parameters. Polarization gives the same kind of bound for the associated symmetric $j$-linear form on $j$ separate unit cubes. Feed independent signs into its last $j-1$ arguments, then maximize over the first cube. The expected sum of absolute values of the resulting coefficients is bounded. Each such coefficient has $L^1$ norm at least a fixed multiple of its $L^2$ norm, by the fourth-moment inequality for sign polynomials of fixed degree and interpolation. Its $L^2$ norm is the Euclidean norm of the corresponding first-index slice of the coefficient tensor, by orthogonality. Hence the sum of the slice norms is bounded. Slice norms are invariant on each orbit of variables, so each is $O(1/h)$, and the sum of their squares is $O(1/h)$. Multiplication by $j!$ converts the latter to the squared coefficient sum in the ordinary basis of distinct subsets. Summing over $j\ge1$ proves the lemma.
\end{proof}

The fixed-moment inequality used here and below follows by reduction to multilinear form in two-point variables. For each fixed integer $s\ge2$ and centered standardized two-point variable $\zeta$ there is a constant $C_s$ with
\[
 \E(a+b\zeta)^{2s}\le(a^2+C_sb^2)^s\qquad\text{for all real }a,b,
\]
by expansion, centering and elementary Young inequalities. Split off one bit and apply Minkowski's inequality in $L^s$ to the two squares. Induction bounds the squared $L^{2s}$ norm by the sum of the squared coefficients weighted by $C_s$ to the power of their degrees. This also upgrades the variance bound of Lemma~\ref{lem:repair-polyfact} to a centered $2s$-th moment $O(h^{-s})$.

\begin{lemma}[Uniform cell variances]\label{lem:repair-cells}
Over the frames and the mask,
\begin{equation}\label{eq:repair-cellmax}
 \max_{i\in I}n\E_Or_i^2\le\eta^2/p_0+o_{\PP}(1).
\end{equation}
\end{lemma}

\begin{proof}
Condition on cell $i$ being erased, and apply Lemma~\ref{lem:repair-polyfact} to $f=\E_{\bar U,\bar V}w_i$. It is a bounded polynomial of fixed degree in the remaining mask bits after multilinearization. The group of row and column permutations fixing $i$ has smallest remaining orbit size $n-1$. Taking $s=4$ in the moment upgrade and a union bound over the $n^2$ choices of $i$ gives
\[
 \max_{i\in I}\bigl|w_i-n\E(r_i^2\mid i\in I)\bigr|\to0\quad\text{in probability}.
\]
The scalar expectation is the same for all $i$. Since $r$ vanishes off $I$,
\[
 n\E(r_i^2\mid i\in I)=\E|r|_2^2/p_0\le\eta^2/p_0+o(1),
\]
by the assumed good event and uniform integrability from Lemma~\ref{lem:repair-moments}.
\end{proof}

This is a statement before drawing the relative orientation $O$. The pointwise maximum of the actual errors need not be this small.

\subsection{Conditional variance matrices after drawing the orientation}\label{sec:repair-variance}

Condition on the two frames and the initial mask, on the gap event. Let
\[
 L=BR^\top G^{-1},\qquad F_i=\operatorname{reshape}(Le_i),\quad i\in I.
\]
Here $L$ maps into normal $n\times n$ matrices, $RL=I$ on the erased coordinates, and $\|L\|^2\le1/g$, since $L^\top L=G^{-1}$. Thus $D_i=F_iF_i^\top$ satisfies $0\le D_i\le g^{-1}I$ and $\sum_iD_i\le(n/g)I$, by the partial trace of $LL^\top$. The same bounds hold for $D_i=F_i^\top F_i$. In either case set $W=\sum_ir_i^2D_i$. By~\eqref{eq:repair-cellmax},
\[
 \|\E_OW\|\le\eta^2/(p_0g)+o_{\PP}(1).
\]

\begin{lemma}[Concentration of the variance matrices]\label{lem:repair-variance}
In either case $\|W-\E_OW\|\to0$ in probability. In particular both variance matrices $\sum_ir_i^2F_iF_i^\top$ and $\sum_ir_i^2F_i^\top F_i$ have norm at most $\eta^2/(p_0g)+o_{\PP}(1)$.
\end{lemma}

The following fourth-moment proof retains the operator norm, and it uses no independence of the summands.

\begin{proof}
Write $N=W-\E_OW$ and $J$ for the ambient derivative of $r$ with respect to $O$. For ambient coordinates $u$ put $H_u=\partial_uW$. As positive operators,
\[
 \sum_uH_u^2\le4\|J\|^2\sum_ir_i^2D_i^2\le(4/g)\|J\|^2W.
\]
This follows by testing on a vector $x$ and applying $J^\top$ to the list of vectors $r_iD_ix$. Put $K=\|\sum_uH_u^2\|$. By~\eqref{eq:repair-entry}, the deterministic partial trace bound and the derivative moments of Lemma~\ref{lem:repair-moments}, $\E_OK^2=O(\log^2n)$.

On each component of the orthogonal group of order $k$, the logarithmic Sobolev inequality of~\cite[Theorem~5.16]{Meckes}, with constant $4/(k-2)$ in the Hilbert--Schmidt metric, implies by the standard linearization the Poincar\'e inequality $\operatorname{Var}f\le\frac{4}{k-2}\E|\nabla f|^2$; the intrinsic gradient is at most the ambient one. Since $k/n\to a$, the constant is at most $C/n$. Apply this entrywise. It holds also for $W$ and $N^2$ on the full group: by the unused-row observation in the proof of Lemma~\ref{lem:repair-moments} the two components have equal means, so the variance over the full group is the average of the two component variances. For vector tests of $N$ this gives $\E_ON^2\preceq(C/n)\E_O\sum_uH_u^2$, hence $\|\E_ON^2\|=O(\log n/n)$. Next apply the inequality to $N^2$ with Frobenius loss. Using the ordinary unnormalized trace,
\[
\begin{aligned}
 \E_O\Tr N^4&\le\Tr(\E_ON^2)^2+(C/n)\,\E_O\sum_u\|NH_u+H_uN\|_F^2\\
 &\le O(\log^2n/n)+(C'/n)\,\E_O[K\Tr N^2].
\end{aligned}
\]
Since $(\Tr N^2)^2\le n\Tr N^4$, solving this quadratic inequality gives $\E_O\Tr N^4=O(\log^2n/n)$. As $\|N\|^4\le\Tr N^4$, this proves the first assertion. The second follows from the bound on $\|\E_OW\|$.
\end{proof}

\subsection{Fresh thinning}\label{sec:repair-thinning}

Let $\tau_i$ be the independent retention indicators, of mean $\theta$, drawn last. Add to $Z$ the normal correction
\[
 \Delta=-\sum_{i\in I}\frac{(\tau_i-\theta)\,r_iF_i}{1-\theta}.
\]
Since $RL=I$, this cancels $S+Z$ exactly on every retained erasure: at a retained erasure the coefficient is $-(1-\theta)r_i/(1-\theta)=-r_i$. On the other cells there is no constraint. Condition on all previous variables. By symmetrizing with an independent copy of $\tau$, then inserting fair signs in the differences and using the contraction principle,
\[
 \E_\tau\|\Delta\|\le\frac{\sqrt{\pi/2}}{1-\theta}\,\E_\gamma\Bigl\|\sum_{i\in I}\gamma_ir_iF_i\Bigr\|,
\]
where the $\gamma_i$ are independent standard Gaussians. Indeed contractions of sign coefficients follow by Jensen's inequality using biased sign multipliers, and replacing signs by Gaussians follows by averaging their absolute values conditional on their signs.

The squares of the two variance parameters of this Gaussian matrix series are the norms in Lemma~\ref{lem:repair-variance}. Its vectorized covariance has norm at most $\|L\|^2\max_ir_i^2=O_{\PP}(\log n/n)$, by~\eqref{eq:repair-entry}. Thus~\cite[Corollary~2.2 and Lemma~2.5]{BBvH} give
\[
 \E_\tau\|\Delta\|\le\frac{\sqrt{\pi/2}}{1-\theta}\Bigl[\frac{2\eta}{\sqrt{p_0g}}+o_{\PP}(1)\Bigr].
\]
The error in the cited expectation estimate is at most a universal constant times $(\sigma v)^{1/2}\log^{3/4}n$, with $\sigma$ the larger standard deviation parameter and $v$ the square root of the norm of the vectorized covariance. This is why a bound losing $\sqrt{\log n}$ on the main term would be insufficient.

\sub{Proof of Proposition~\ref{prop:repair-thinning}}
For each fixed polynomial computation take the high-probability events above, and apply the conditional Markov inequality at $\eps$ to $\|\Delta\|$; on its complement $Z'=Z+\Delta$ is normal, has $\|Z'\|<c+\eps$, and $S+Z'$ vanishes on the retained erasures. The limit superior of the probability of \emph{nonexistence} of a certificate of norm strictly below $c+\eps$ for the final random mask is at most
\[
 \frac{2\sqrt{\pi/2}\,\eta}{(1-\theta)\,\eps\sqrt{p_0g}}.
\]
That event depends only on the target and the final mask, so its law is the same for every choice of polynomial computation. Send $\eta$ to zero, keeping $\theta,p_0,g,c,\eps$ fixed. This completes the proof. \qed

\section{The threshold and the invariant-norm competitor}\label{sec:threshold}

This section proves Theorems~\ref{thm:threshold} and~\ref{thm:allnorms}. It uses the notation of Section~\ref{sec:geometry}: $M=P_{\Omega^c}$ retains the erasures, $D_c=\{Z:\ BZ=Z,\ \|Z\|\le c\}$, and $|H|_2=\|H\|_F/\sqrt n$. Pairings are the ordinary trace pairing $\langle A,H\rangle=\Tr(A^\top H)$ unless stated otherwise. Only the recovery statement uses the exact certificates of Section~\ref{sec:repair} and Blanchi's theorem, through Lemmas~\ref{lem:geom-gap} and~\ref{lem:geom-exact}; the failure statements do not.

\subsection{Recovery and strict failure}

\begin{lemma}\label{lem:thr-subgrad}
The subdifferential of the nuclear norm at $X$ is $S+D_1$. For every $H$ the one-sided directional derivative of $\|\cdot\|_*$ at $X$ in direction $H$ is
\[
\langle S,H\rangle+\|BH\|_* .
\]
\end{lemma}

\begin{proof}
Use the operator ball support representation $\|Y\|_*=\max_{\|W\|\le1}\langle W,Y\rangle$. Equality at $X$ forces a maximizing contraction $W$ to match every positive singular direction, $U^\top WV=I_k$, and then to have zero cross blocks, $(I-UU^\top)WV=0$ and $U^\top W(I-VV^\top)=0$, by norm saturation. Thus $W=S+Z$ with $Z=BW\in D_1$, and every such matrix attains the maximum. The subdifferential is this maximizing set. The directional derivative is the support function of the subdifferential, $\langle S,H\rangle+\max_{Z\in D_1}\langle Z,H\rangle=\langle S,H\rangle+\|BH\|_*$. This also follows by differentiating a support function through its compact maximizing set.
\end{proof}

A perturbation $H$ keeps the observed entries exactly when $MH=H$; we call such $H$ erased.

\begin{lemma}\label{lem:thr-fail}
If $0\notin M(S+D_1)$, equivalently $\cnorm>1$, then there is an erased $H$ along which the directional derivative of $\|\cdot\|_*$ at $X$ is strictly negative. In particular $X$ is not a minimizer of $\|Y\|_*$ subject to $P_\Omega Y=P_\Omega X$.
\end{lemma}

\begin{proof}
Let $w\ne0$ be the nearest point to zero of the compact convex set $M(S+D_1)$, and put $H=-w$. Then $MH=H$. By the projection inequality $\langle M(S+Z),w\rangle\ge\|w\|_F^2$ for every $Z\in D_1$. Since $MH=H$, Lemma~\ref{lem:thr-subgrad} gives the derivative
\[
\max_{Z\in D_1}\langle S+Z,H\rangle=-\min_{Z\in D_1}\langle M(S+Z),w\rangle\le-\|w\|_F^2<0 .
\]
Hence $\|X+tH\|_*<\|X\|_*$ for small $t>0$, and $X+tH$ agrees with $X$ on $\Omega$.
\end{proof}

\begin{lemma}\label{lem:thr-unique}
Suppose $\cnorm<1$, and let $R$ restrict to the erased set. If $RBR^\top$ has smallest eigenvalue $g>0$, then $X$ is the unique minimizer of $\|Y\|_*$ subject to $P_\Omega Y=P_\Omega X$.
\end{lemma}

\begin{proof}
Let $Z_0$ attain $\cnorm$, so $BZ_0=Z_0$, $\|Z_0\|=\cnorm$ and $M(S+Z_0)=0$. For a nonzero erased $H$ we have $\langle S+Z_0,H\rangle=0$, so $\langle S,H\rangle=-\langle Z_0,BH\rangle\ge-\cnorm\|BH\|_*$. Also $\|BH\|_F^2=\langle H,BH\rangle\ge g\|H\|_F^2$ by the gap, so $BH\ne0$. By Lemma~\ref{lem:thr-subgrad} the directional derivative is at least $(1-\cnorm)\|BH\|_*>0$. Convexity yields $\|X+H\|_*>\|X\|_*$ for every nonzero erased $H$, which is uniqueness.
\end{proof}

These are global statements about every positive diagonal $\Sigma$. They do not presume uniqueness of low-rank completion outside the convex program. The criterion follows the finite-dimensional geometry in~\cite{Kline}, Section ``Basis pursuit: the criterion and its converse'', with the nuclear norm in place of the $\ell_1$ norm.

\begin{proof}[Proof of Theorem~\ref{thm:threshold}]
If $b<b_1$, then $\cnorm>1$ with probability tending to one by Theorem~\ref{thm:certificate} (Lemma~\ref{lem:geom-transfer} at $c=1$), and Lemma~\ref{lem:thr-fail} shows that $X$ is not a minimizer. Below the threshold the truth thus fails even to minimize.

If $b>b_1$, then $\cnorm<1$ with probability tending to one by Lemma~\ref{lem:geom-exact} at $c=1$. The erasure fraction tends to $1-b<1-b_1<1-a(2-a)=q$, by Lemma~\ref{lem:geom-bc}. Hence the gap of $RBR^\top$ holds with probability tending to one by the same initial-mask argument, Lemma~\ref{lem:geom-gap}. Lemma~\ref{lem:thr-unique} shows that $X$ is the unique minimizer.
\end{proof}

\begin{remarkx}\label{lem:thr-almt}
At $c=1$ the function $\bc$ is the Gaussian threshold for nuclear-norm recovery of Amelunxen, Lotz, McCoy and Tropp~\cite[Proposition~4.7, equation~(4.8)]{ALMT}; Section~\ref{sec:geometry} identifies it as the limit of $\sdim(K_1^\circ)/N$. The coordinate conclusion of Theorem~\ref{thm:threshold} is the extension to sampled entries. At $a=1/2$ the threshold is approximately $0.9054$ observed. No statement at $b=b_1$ about the probability of exact recovery is made.
\end{remarkx}

\subsection{Simultaneous failure of all orthogonally invariant norms}

Assume $b<b_1$. We show that one missing-entry direction strictly decreases all Ky Fan sums when the largest multiplicity among the positive singular values is $o(n)$. It suffices to handle a fixed slightly higher $b$ still below $b_1$, to avoid endpoint cases: under the inclusion coupling of Section~\ref{sec:geometry}, a competitor that agrees with $X$ on a larger observed set agrees with it on a smaller one. We give a quantitative construction.

Let $f$, $Z_j$ and the rate of Lemma~\ref{lem:geom-rate} be those of Section~\ref{sec:geometry} at $c=1$, with $M=P_{\Omega^c}$.

\begin{lemma}\label{lem:thr-witness}
There are a constant $\gamma>0$ and, for every sufficiently large fixed $j$, an erased matrix $r$ depending only on $S$, $B$ and the mask, such that with probability tending to one
\begin{equation}\label{lem:thr-eq1}
\langle S,r\rangle-\|Br\|_*\ge\gamma^2n/2
\end{equation}
and $\|r\|\le C_j$ for a constant $C_j$.
\end{lemma}

\begin{proof}
Let $r^*=M(S+Z^*)$ for a minimizer $Z^*$ of $f$ on $D_1$. By Lemma~\ref{lem:geom-transfer}, with probability tending to one $|r^*|_2\ge\gamma$ for some fixed $\gamma>0$. The point $r^*$ is the projection of zero onto the convex image $M(S+D_1)$, so $\langle M(S+Z),r^*\rangle\ge\|r^*\|_F^2$ for every $Z\in D_1$. Since $Mr^*=r^*$, minimizing over $Z\in D_1$ gives, with unnormalized trace pairing,
\[
\langle S,r^*\rangle-\|Br^*\|_*\ge\|r^*\|_F^2 .
\]
Replace $r^*$ by $r=M(S+Z_j)$ at a sufficiently large fixed $j$. The projection inequality gives $|r-r^*|_2^2\le2(f(Z_j)-\min f)\le1/j$, by Lemma~\ref{lem:geom-rate} with $c=1$. Each term on the left divided by $n$ is $1$-Lipschitz in $|\cdot|_2$, by Cauchy--Schwarz: $|\langle S,h\rangle|/n\le\sqrt{k/n}\,|h|_2$ and $\|Bh\|_*/n\le|Bh|_2\le|h|_2$. Hence with high probability the left side is at least $n(\gamma^2-2/\sqrt j)$, which gives~\eqref{lem:thr-eq1} for large $j$.

We use instead a witness with bounded operator norm. Fix $j$ as above, and let $r$ be the residual obtained when the clips in the first $j$ iterations are replaced by odd polynomials to a fixed accuracy, as in the second paragraph of the proof of Lemma~\ref{lem:geom-poly}; that replacement step does not use the hypothesis $b_0>b_{c_0}$. Then $|r-M(S+Z_j)|_2$ is at most $j$ times the accuracy, so the argument above applies to $r$ once the accuracy is chosen small enough after $j$. Its operator norm is at most a constant $C_j$ with probability tending to one, by the uniform polynomial bounds of Section~\ref{sec:repair}, which hold for every binary mask and do not use the spectral gap. This witness depends only on $S$, $B$ and the mask.
\end{proof}

\begin{lemma}\label{lem:thr-pd}
Suppose the largest multiplicity among $\sigma_1,\dots,\sigma_k$ is $o(n)$, and let $r$ be as in Lemma~\ref{lem:thr-witness}. With probability tending to one, on every block of indices with equal positive singular values the compression of the symmetric part of $U^\top rV$ is positive definite, simultaneously for all blocks.
\end{lemma}

\begin{proof}
Conditional on $S$, $B$ and the mask, the simultaneous rotation of both positive singular frames is independent and uniform on $O(k)$: fix bases $U_0,V_0$ with $U_0V_0^\top=S$; then $U=U_0H$ and $V=V_0H$ with $H$ uniform on $O(k)$ and independent of $r$. In these fixed bases for the polar isometry, form the symmetric part $D$ of the positive $k\times k$ block $U_0^\top rV_0$. Its trace is $\langle S,r\rangle\ge\gamma^2n/2$, and $\|D\|\le C_j$. The actual block $U^\top rV$ has symmetric part $H^\top DH$.

For a unit test vector $x$, the vector $Hx$ is uniform on the sphere, and $x^\top H^\top DHx$ concentrates around $\Tr D/k\ge\gamma^2n/(2k)$ by sphere concentration. On a block of size $o(n)$ take a $1/4$-net for the deviation from this scalar. The net costs $\exp(o(n))$, and there are at most $n$ blocks. Hence the compression of $H^\top DH$ to every equal-positive-singular-value block is positive definite with probability tending to one, simultaneously. This does not require a lower bound on a singular-value spacing.
\end{proof}

\begin{lemma}\label{lem:thr-kyfan}
On the event of Lemmas~\ref{lem:thr-witness} and~\ref{lem:thr-pd}, write $s_i(Y)$ for the sum of the $i$ largest singular values of $Y$. For some $t>0$ the matrix $Y=X-tr$ satisfies $P_\Omega Y=P_\Omega X$ and $s_i(Y)<s_i(X)$ for every $i=1,\dots,n$.
\end{lemma}

\begin{proof}
Along $X-tr$, at $t=0+$ all $k$ positive singular values have strictly negative first derivatives. Indeed apply the symmetric dilation to $X$ and to the perturbation. Restricted to an eigenspace at a positive, possibly repeated, singular value, the perturbation is exactly the negative of the compressed symmetric block of Lemma~\ref{lem:thr-pd}. The first derivatives are its eigenvalues, as follows by orthogonal block decomposition and the Schur complement against the separated eigenvalues at fixed $n$. Thus every partial sum through $k$ decreases for all sufficiently small positive $t$.

The full sum $s_n=\|\cdot\|_*$ decreases, since by Lemma~\ref{lem:thr-subgrad} and~\eqref{lem:thr-eq1} its derivative in direction $-r$ is $-\langle S,r\rangle+\|Br\|_*\le-\gamma^2n/2<0$. The intervening sums $s_i$, $k<i<n$, are bounded by the full sum, and at $X$ they had the same value as that full sum. Hence for some $t>0$ all $n$ partial sums are strictly smaller than at $X$. The entries on the observations are unchanged because $r$ is erased.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:allnorms}]
Take $Y=X-tr$ from Lemma~\ref{lem:thr-kyfan}; $Y\ne X$ since $\langle S,r\rangle>0$. Every orthogonally invariant norm is a support function against its invariant dual ball. By the singular-value trace inequality, a maximizing dual matrix for $Y$ can be aligned with $Y$, so that $\|Y\|=\sum_iw_i\sigma_i(Y)$ with nonnegative nonincreasing weights $w_1\ge\dots\ge w_n\ge0$, not all zero. The same weights aligned with $X$ give a matrix of the dual ball, so $\|X\|\ge\sum_iw_i\sigma_i(X)$. Summation by parts with $w_{n+1}=0$ gives
\[
\|X\|-\|Y\|\ge\sum_{i=1}^n(w_i-w_{i+1})\bigl(s_i(X)-s_i(Y)\bigr)>0,
\]
since every weight difference is nonnegative and at least one, including the last against zero, is positive.
\end{proof}

This is one competitor for all norms, even if the norm is chosen after seeing the data. No comparable simultaneous assertion is made here for macroscopic equal positive singular blocks, or for nonconvex rank objectives.

\section{Recovery at the dimension count}\label{sec:dimension}

This section proves Theorem~\ref{thm:dimension} and Corollary~\ref{cor:separation}. The procedure uses only fixed polynomials, an independent reserve of observations and one convex optimization. It uses the limiting string calculation of Section~\ref{sec:paths} and the variance estimates of Section~\ref{sec:repair}. No coupling with a uniformly random projection is needed here.

Fix $1/2\le a<1$ with $k/n\to a$, and $b>a(2-a)$. A known overall scale can be divided out, so we take $s=1$. In this section we write
\[
c=1-a,
\]
so that $a(2-a)=1-c^2$; the cap $c$ of Section~\ref{sec:geometry} does not appear. All coefficients below are design constants for fixed $a$ and $b$, and all spectra are preselected: the event is asserted separately for each deterministic spectrum sequence. The frames are independent and uniformly random, and all Haar concentration estimates use $k$ proportional to $n$. We write $\|\cdot\|$ for the operator norm and $|H|_2=\|H\|_F/\sqrt n$, and use normalized trace inner products $\Tr(A^\top H)/n$ in the limiting calculations. For an odd integer $j$ and a matrix $Z$ put $[Z]^j=Z(Z^\top Z)^{(j-1)/2}$, the odd singular power.

\subsection{The pilot iteration}\label{lem:dim-sec-pilot}

Choose a fixed pilot observation rate $\beta$ strictly between $a(2-a)$ and $b$. Let $\Omega_0$ be an independent Bernoulli$(\beta)$ pilot set, $M_0=I-P_{\Omega_0}$ the projection onto pilot erasures, $p_0=1-\beta$, and
\[
\omega^2=\frac{1-\beta}{\beta}.
\]
(Section~\ref{lem:dim-sec-cert} explains how the pilot is drawn from the actual observations.) For a positive scalar $v$ put $m=a+v$ and define the scalar coefficients $l$, $D$ as in Lemma~\ref{lem:dim-filter} below, and
\[
C=\frac{a\bigl(c^2+4(2a-1)v\bigr)}{m},\qquad\rho=\frac vm+\frac{vC^2}{D}.
\]
For a matrix $Z$ define
\[
J=[Z]^5-2[Z]^3+Z,\qquad R=J-\frac lm\,Z,\qquad L=\frac vm\,Z+\frac{vC}{D}\,R,\qquad V_v(Z)=Z-\frac{L}{\rho}.
\]
Starting with $Z_0=P_{\Omega_0}X/\beta$ and $v_0=\omega^2a$, iterate
\[
A_i=V_{v_i}(Z_i),\qquad Z_{i+1}=A_i+P_{\Omega_0}(X-A_i)/\beta,\qquad v_{i+1}=\omega^2v_i\Bigl(\frac1{\rho_i}-1\Bigr),
\]
where $\rho_i$ is $\rho$ evaluated at $v_i$. The output $A$ is one of the $A_i$, taken before observation replacement, at a fixed index chosen in Section~\ref{lem:dim-sec-design}. All data operations use just the pilot entries and their locations. Each step is a fixed degree-five matrix polynomial with coefficients depending only on $a$, $b$ and $i$. Both the algorithm and the guarantee use the same pilot entries in every iteration.

\subsection{The limiting calculation}\label{lem:dim-sec-limit}

For the analysis consider first the exactly flat pilot target $S=UV^\top$ in place of $X$, in the limiting string algebra of Section~\ref{sec:paths}. Let $\xi=(M_0-p_0I)/\sqrt{p_0(1-p_0)}$ be the standardized erasure projection, so that
\[
P_{\Omega_0}/\beta=I-\omega\xi .
\]
Section~\ref{sec:paths} shows that $\xi$ maps a cross-type string that is not a single bare letter to a bare letter of the same norm, in the limiting orthonormal basis. Hence the initial $Z_0=S-\omega\xi S$ equals $S$ plus a combination $N$ of bare letters, of squared normalized norm $\omega^2|S|_2^2\to\omega^2a=v_0$.

Suppose at some fixed step $Z=S+N$, where $N$ is a linear combination of bare letters of squared normalized norm $v$. For calculating trace moments the combination has the law of a square real matrix with independent Gaussian entries of variance $v/n$, independent of the deterministic algebra. This follows either by the creation rule or by the Gaussian realization in Section~\ref{sec:paths}. In this calculation the deterministic partial isometry in Gaussian coordinates is fixed independently of every Gaussian generator; adaptively choosing it in singular bases of the noise can invalidate the moment formulas. Its fixed canonical basis is available because the physical Haar bases have been removed in the path calculation. Coefficients and normalized traces here are limiting ones.

\begin{lemma}\label{lem:dim-moments}
Let $Z=S+N$ as above, with rank fraction $a$ and normalized noise variance $v$. The limiting normalized moments $M_j=\lim\Tr\bigl((ZZ^\top)^j\bigr)/n$ satisfy $M_0=1$, $M_j(0)=a$ for $j>0$, and
\[
\frac{dM_j}{dv}=j\sum_{i=0}^{j-1}M_iM_{j-1-i}.
\]
Consequently
\begin{align*}
M_1&=a+v,\\
M_2&=a+4av+2v^2,\\
M_3&=a+(6a+3a^2)v+15av^2+5v^3,\\
M_4&=a+(8a+8a^2)v+(28a+28a^2)v^2+56av^3+14v^4,\\
M_5&=a+(10a+15a^2)v+(45a+90a^2+15a^3)v^2+(120a+180a^2)v^3+210av^4+42v^5.
\end{align*}
Moreover the normalized pairing of $N$ with $[Z]^{2j-1}$ equals $(v/j)\,dM_j/dv$.
\end{lemma}

\begin{proof}
Differentiate with $N=\sqrt v$ times a standard Gaussian combination. The derivative of $M_j$ is $j/v$ times the normalized pairing of $N$ with $[Z]^{2j-1}$, and cutting the distinguished Gaussian at each opposite position gives the formula. This is a fixed polynomial identity, so taking coefficients or differentiating the limiting polynomial is legitimate. Direct integration gives the displayed moments.
\end{proof}

In particular the normalized pairings of $N$ with $Z$, $[Z]^3$ and $[Z]^5$ are $v$, $2vM_1$ and $v(2M_2+M_1^2)$.

\begin{lemma}\label{lem:dim-filter}
Put
\[
l=M_3-2M_2+M_1,\qquad D=M_5-4M_4+6M_3-4M_2+M_1-\frac{l^2}{m}.
\]
In the limiting algebra, $R$ is orthogonal to $Z$, has squared norm $D$, and pairs with $N$ to give $vC$, since
\[
C=2M_2+M_1^2-4M_1+1-\frac lm .
\]
For $1/2\le a<1$ and $0<v\le c^2/(2-a)$ we have $D>0$. Then $L$ is the orthogonal projection of $N$ onto the span of $Z$ and $R$, $\rho$ is its squared norm divided by $v$, $0<\rho<1$, and $V_v(Z)-S$ is orthogonal to $N$ and has squared norm $v(1/\rho-1)$.
\end{lemma}

\begin{proof}
The squared norm of $Z$ is $M_1=m$, and its pairing with $J$ is $l$, so $R$ is orthogonal to $Z$ and has squared norm $\|J\|^2-l^2/m=D$. By Lemma~\ref{lem:dim-moments} the pairing of $N$ with $J$ is $v(2M_2+M_1^2-4M_1+1)$, and the pairing with $Z$ is $v$, which gives $\langle N,R\rangle=vC$ with $C$ as displayed; this agrees with the closed form of $C$ above. Hence $L=(\langle N,Z\rangle/m)Z+(\langle N,R\rangle/D)R$ is the orthogonal projection of $N$, with squared norm $v^2/m+v^2C^2/D=v\rho$, provided $D>0$. Since $m-v=a$, we have $1-\rho=(aD-mvC^2)/(mD)$. Substituting the moments of Lemma~\ref{lem:dim-moments} gives the polynomial identity
\[
 aD-mvC^2=a\,v\,Q,\qquad Q=a(2-a)c^2-a(9a^2-26a+13)v+(50a^2-4a+4)v^2+(85a-16)v^3+17v^4 .
\]
For $1/2\le a<1$ the part of $Q$ linear in $v$ is at least the smaller of its values $a(2-a)c^2>0$ at $v=0$ and $ac^2(2a-1)(9-4a)/(2-a)\ge0$ at $v=c^2/(2-a)$, and the remaining terms are positive for $v>0$. Hence $Q>0$ on $0<v\le c^2/(2-a)$, so $aD>mvC^2\ge0$. This gives $D>0$ and $\rho<1$; also $\rho\ge v/m>0$. Finally $V_v(Z)-S=N-L/\rho$. Since $\langle N,L\rangle=|L|^2=v\rho$, this is orthogonal to $N$, and its squared norm is $v-2v+v/\rho=v(1/\rho-1)$.
\end{proof}

\begin{lemma}\label{lem:dim-bare}
In the setting of Lemma~\ref{lem:dim-filter}, the error $V_v(Z)-S$ has zero projection on every bare letter. Consequently, if $Z_i=S+N_i$ with $N_i$ a bare-letter combination of squared norm $v_i$, then $Z_{i+1}=S+N_{i+1}$ with $N_{i+1}$ a bare-letter combination of squared norm $v_{i+1}=\omega^2v_i(1/\rho_i-1)$.
\end{lemma}

\begin{proof}
In products of $S$, $N$ and their transposes, the only possible one-letter term with no deterministic neighbors is in direction $N$, for the $L$-to-$R$ output. This follows by expanding the multiplication rules of Section~\ref{sec:paths}, since the unpaired bare factor is a copy of $N$ and contractions are scalar. Naming a letter by an earlier inside string never identifies it with a product in the orthonormal basis. Since $V_v(Z)-S$ is orthogonal to $N$ by Lemma~\ref{lem:dim-filter}, its bare-letter component vanishes. Hence $\xi$ applied to this error gives only bare letters and preserves its norm. Since
\[
Z_{i+1}-S=(I-P_{\Omega_0}/\beta)(A_i-S)=\omega\xi(A_i-S),
\]
the stated recursion follows. The argument takes place in the limiting algebra, so vanishing normalized errors at finite $n$ are harmless by the fixed-product moment bounds of Section~\ref{sec:paths}.
\end{proof}

The zero bare-letter component of the error is what lets the reused pilot act as fresh noise at every step.

\subsection{The scalar inequality}\label{lem:dim-sec-scalar}

\begin{lemma}\label{lem:dim-scalar}
For $1/2\le a<1$ and $0<v\le c^2/(2-a)$ we have $\rho>c^2$.
\end{lemma}

\begin{proof}
In this proof only, $A,B,G,H,I,K$ denote scalars. Let $D_j$ be the coefficients of $mD/v$ in ascending powers of $v$ through degree five. The expansions of Lemma~\ref{lem:dim-moments} give
\begin{align*}
D_0&=ac^2, & D_1&=a(6a^3-10a^2+14a-6), & D_2&=7a(15a^2-6a+1),\\
D_3&=135a^2-20a+4, & D_4&=102a-16, & D_5&=17.
\end{align*}
Multiplying $\rho-c^2$ by $m^2D/(va)$ gives
\[
a\bigl[c^2+4(2a-1)v\bigr]^2-\bigl[c^2-(2-a)v\bigr]\frac{mD}{v}=v\bigl[A+Bv+Gv^2+Hv^3+Iv^4+Kv^5\bigr],
\]
where
\begin{align*}
A&=a^2c^2(1+10a-6a^2), & B&=16a(2a-1)^2+(2-a)D_1-c^2D_2,\\
G&=(2-a)D_2-c^2D_3, & H&=(2-a)D_3-c^2D_4,\\
I&=(2-a)D_4-17c^2, & K&=17(2-a).
\end{align*}
Since $m$, $D$, $v$ and $a$ are positive, it suffices to show that the bracket is positive. The checks below use only $1/2\le a\le1$.
\begin{itemize}
\item $0\le A\le31/96$, since $ac\le1/4$ and $1+10a-6a^2\le31/6$. With $z=2a-1$,
\[
16(B+8A)/a=5+40z+186z^2+168z^3-55z^4-24z^5\ge0 .
\]
\item $G\ge2$. Indeed $(2-a)D_2$ has derivative at least $7\cdot(3/4)\cdot9$, whereas the derivative of $c^2D_3$ is $c(-540a^2+330a-28)\le1$. At $a=1/2$, $G=9/4$.
\item $H\ge32$, since $(2-a)D_3$ is increasing (its derivative $-405a^2+580a-44$ is positive) and $c^2D_4$ is decreasing. At $a=1/2$, $H=263/8$. Also $I,K>0$.
\end{itemize}
Since $v\le c^2/(2-a)\le1/6$, the bracket is at least $A(1-8v)+2v^2+32v^3$. This is positive through $v=1/8$. Above $1/8$ the last two terms are at least $6v^2$, and $6v^2/(8v-1)\ge1/2>A$ on $(1/8,1/6]$. This proves the strict inequality.
\end{proof}

\begin{lemma}\label{lem:dim-pilot}
In the limiting algebra for the flat target, $0<v_i\le v_0<c^2/(2-a)$ for all $i$, and $v_{i+1}\le\omega^2(c^{-2}-1)\,v_i$ with $\omega^2(c^{-2}-1)<1$. The squared normalized norm of $A_i-S$ equals $v_i(1/\rho_i-1)<v_i(c^{-2}-1)$. Consequently, for any fixed accuracy there is a finite pilot length, independent of $n$, for which $|A_i-S|_2$ is below that accuracy with probability tending to one.
\end{lemma}

\begin{proof}
Initially $v_0=a(1-\beta)/\beta<c^2/(2-a)$, which is equivalent to $\beta>a(2-a)$. By Lemma~\ref{lem:dim-scalar}, as long as $v_i$ is in this interval each step has multiplier $\omega^2(1/\rho_i-1)<\omega^2(c^{-2}-1)$, and $\omega^2(c^{-2}-1)<1$ is again equivalent to $\beta>a(2-a)$. So we stay in the interval, and $v_i$ decreases geometrically. Lemma~\ref{lem:dim-filter} gives the squared norm of $A_i-S$. The finite-$n$ statement follows from the limiting one by Lemma~\ref{lem:dim-bare}.
\end{proof}

At $a=1/2$ this filter and the half-rank filter of Remark~\ref{lem:dim-half} need not have the same span for positive $v$. Either filter works.

\begin{remarkx}[A half-rank filter]\label{lem:dim-half}
At $a=1/2$ the following filter may be used instead; in this remark only, the letters $m,x,t,D,\rho,R,L$ refer to it. Take $\beta$ strictly between $3/4$ and $b$, and $v_0=\omega^2/2$. For a positive scalar $v$ put
\[
m=\tfrac12+v,\qquad x=\frac1{2m},\qquad t=1-x=\frac vm,\qquad D=1-3x^3+4x^4-x^5-x^6,\qquad\rho=t\Bigl(1+\frac{x^6}{D}\Bigr).
\]
For an argument $Z$ write $Y=Z/\sqrt m$, and set
\[
R=[Y]^5-4[Y]^3+(3+x^3)Y,\qquad L=\frac v{\sqrt m}\Bigl[Y+\frac{x^3}{D}R\Bigr],\qquad V_v(Z)=Z-L/\rho,
\]
with the same updates as in Section~\ref{lem:dim-sec-pilot}. Write $m_j$ for the normalized $j$-th moment of the singular values of $Y$. The even moments are
\[
m_2=1,\quad m_4=2,\quad m_6=5-x^3,\quad m_8=14-8x^3+2x^4,\quad m_{10}=42-45x^3+20x^4-x^5 .
\]
For verification form the symmetric dilation of $Y$. The deterministic part has even moments $(2x)^j/2$ at order $2j$ for $j\ge1$, with odd moments zero. The Gaussian off-diagonal part has variance parameter $t$. In a moment expansion, paired Gaussian occurrences must be noncrossing at leading order, and each innermost closure takes the scalar trace on the opposite block. Both diagonal block traces for a contiguous even power coincide by the two singular spectra, and an odd power is off diagonal. Thus if $F(z)=1+\sum_jm_{2j}z^{2j}$, the interval after a Gaussian opening contributes $tz^2F(z)$ on closure. Reading a word from the outside, every deterministic factor left outside the Gaussian pairs has a sequence of such closed intervals in each gap, including both ends. Equivalently
\[
F(z)=\sum_{j\ge0}d_{2j}z^{2j}\bigl(1-tz^2F(z)\bigr)^{-2j-1},\qquad d_0=1,\quad d_{2j}=(2x)^j/2\ (j\ge1).
\]
This formal recursion produces the displayed coefficients by successive substitution. It follows directly from the Gaussian integration-by-parts recursion of Section~\ref{sec:paths}. In the same way the normalized inner products of $N$ with $Y$, $[Y]^3$, $[Y]^5$ are $v/\sqrt m$ times $1$, $2m_2$, $2m_4+m_2^2$, by pairing the distinguished $N$ against each opposite Gaussian position. It follows that $Y$ and $R$ are orthogonal, their squared norms are $1$ and $D$, and the normalized $\langle N,R\rangle$ equals $(v/\sqrt m)x^3$. Hence $L$ is the orthogonal projection of $N$ onto their span, with squared norm $v\rho$. For $0<t\le1/4$ the denominators are positive; for example
\[
D=t(4-10t+17t^2-16t^3+7t^4-t^5).
\]
More precisely $\rho>1/4$, since
\[
4tx^6-(1-4t)D=t^2(2+3t+4t^2-11t^3+5t^4)>0 .
\]
Also $\rho<1$, since $1-\rho=x(3-5t+7t^2-6t^3+2t^4)/(4-10t+17t^2-16t^3+7t^4-t^5)$, whose numerator quartic has no real root. Therefore $V_v(Z)-S=N-L/\rho$ is orthogonal to $N$ and has squared norm $v(1/\rho-1)\le3v$. The zero bare-letter argument of Lemma~\ref{lem:dim-bare} applies unchanged. Initially $t=1-\beta<1/4$, and $v$ decreases by at least the geometric factor $3\omega^2<1$.
\end{remarkx}

\subsection{A fixed interval of spectra}\label{lem:dim-sec-spectra}

Write $A(X)$ for the output of a fixed number of pilot steps applied to the data of $X$, and $A(S)$ for the same computation applied to the flat target on the same pilot locations.

\begin{lemma}\label{lem:dim-interval}
Fix $\eta>0$ and choose the pilot length so that the flat limiting normalized error of Lemma~\ref{lem:dim-pilot} is below $\eta/4$. There is $d\in(0,1/2]$, depending on $a$, $b$ and $\eta$, such that for every deterministic spectrum with $\sigma_i\in[1-d,1+d]$ for all $i$, with probability tending to one $|S-A(X)|_2\le\eta$.
\end{lemma}

\begin{proof}
The operator norms of all matrices in this fixed pilot are bounded by fixed constants with high probability, uniformly for $\Sigma$ with entries in $[1/2,3/2]$. To see this, generate the frames as in Section~\ref{sec:repair}: take independent full Haar frames and insert an independent $k\times k$ Haar matrix $O$ in the nonzero block, so that $X=UO\Sigma V^\top$ and $S=UOV^\top$. Both initial maps in $O$ have bounded Euclidean norm and are odd. All the induction and directional bounds of Section~\ref{sec:repair} for fixed odd polynomial computations apply, including jointly for the flat and nonflat runs on the same data locations. On these bounded balls the fixed singular polynomials are Lipschitz in Frobenius norm with fixed constants, by telescoping. The pilot masks are Euclidean contractions. Therefore
\[
|A(X)-A(S)|_2\le C_{\beta,\eta}\,|X-S|_2\le C_{\beta,\eta}\max_j|\Sigma_{jj}-1|
\]
on an event of probability tending to one, using $|X-S|_2\le\sqrt{k/n}\,\max_j|\Sigma_{jj}-1|$. The constant does not depend on the spectrum in this interval. By Lemma~\ref{lem:dim-pilot}, $|A(S)-S|_2<\eta/4$ with probability tending to one. Choosing $d$ sufficiently small after choosing $\eta$ gives $|S-A(X)|_2\le\eta$ with high probability. This step needs only continuity at one flat spectrum, with a fixed iteration count.
\end{proof}

\subsection{Exact tilted certificate}\label{lem:dim-sec-cert}

Let $R_0$ restrict to the pilot erasures, so $R_0^\top R_0=M_0$, let $B$ be the true normal projection, and put $r=M_0(S-A)$ with $A=A(X)$.

\begin{lemma}\label{lem:dim-gap}
There is a fixed $g>0$ such that $G=R_0BR_0^\top$ has smallest eigenvalue at least $g$ with probability tending to one. One may take $g$ smaller than the limiting lower edge at any fixed erasure density between $p_0$ and $c^2$.
\end{lemma}

\begin{proof}
The pilot erasure density is $p_0=1-\beta<1-a(2-a)=c^2=(1-a)^2$. The operator $B$ is the tensor product of the two complement projections, both of rank $n-k$, so the relevant density in Blanchi's theorem~\cite[Theorem~7.1]{Blanchi} is $q=(1-a)^2$. Apply Lemma~\ref{lem:geom-gap} at $p=p_0$, which uses the same interlacing argument.
\end{proof}

We use the thinning of Section~\ref{sec:repair}, restated for this $r$. Conditional on the frames and the pilot mask on the gap event, let $F_i$, $i$ in the pilot erased set $I$, be the normal matrices obtained by applying $BR_0^\top G^{-1}$ to the coordinate vectors of $I$; they satisfy $(F_i)_l=\delta_{il}$ for $l\in I$. Retain each pilot erasure independently with probability $\theta$, with indicators $T_i$ drawn last, and put
\[
\Delta=-\sum_{i\in I}\frac{(T_i-\theta)\,r_iF_i}{1-\theta}.
\]
Then $B\Delta=\Delta$, and $S-A+\Delta$ vanishes on the retained set. Section~\ref{sec:repair} shows, for an $r$ of this kind with $|r|_2\le\eta$, that $\max_i|r_i|=o_P(1)$, that $\max_{i\in I}n\,\E_Or_i^2\le\eta^2/p_0+o_P(1)$, and that the expected norm of $\Delta$ is controlled by symmetrization, contraction and a Gaussian comparison.

The hypotheses of Section~\ref{sec:repair} apply to $r$. The two starting matrices $S$ and $X$ are jointly odd linear images of the common orientation $O$, with bounded norms, bounded frame derivatives, and row-column permutation equivariance after averaging over the frames. The computation may use $P_{\Omega_0}=I-M_0$. Neither normality of $S-A$ nor availability of $S$ to the decoder is needed in those estimates.

\begin{lemma}\label{lem:dim-delta}
Fix $\theta\in(0,1)$ with $1-b<\theta p_0<p_0$, and suppose $|S-A|_2\le\eta$ with probability tending to one, where
\[
\frac{2\sqrt{\pi/2}\,\eta}{(1-\theta)\sqrt{p_0g}}<\frac14 .
\]
Then $\|\Delta\|\le1/2$ with probability tending to one.
\end{lemma}

\begin{proof}
For this application a fixed $\eta$ must work, so we strengthen the last estimate of Section~\ref{sec:repair}. For any fixed $h>0$ the same symmetrization, sign contraction and Gaussian comparison hold with the convex nondecreasing function $(\|\cdot\|-h)_+$ in place of the norm, giving
\[
\E_T\bigl(\|\Delta\|-h\bigr)_+\le\E_g\Bigl(\sqrt{\pi/2}\,\Bigl\|\sum_{i\in I}g_ir_iF_i\Bigr\|/(1-\theta)-h\Bigr)_+,
\]
where the $g_i$ are independent standard Gaussians. By Bandeira, Boedihardjo and van Handel~\cite[Corollary~2.2 and Lemma~2.5]{BBvH}, as used in Section~\ref{sec:repair}, the scaled Gaussian norm on the right has conditional mean at most $2\sqrt{\pi/2}\,\eta/[(1-\theta)\sqrt{p_0g}]+o_P(1)$. Its Lipschitz constant in the Gaussian variables is at most $\sqrt{\pi/2}\max_i|r_i|/[(1-\theta)\sqrt g]=o_P(1)$. Gaussian Poincar\'e therefore makes its conditional standard deviation $o_P(1)$. The leading mean bound is below $1/4$; take $h=1/3$. Conditional Markov on the positive part, capped at probability one before averaging, gives $\|\Delta\|\le1/2$ with probability tending to one. This choice precedes the pilot length and the spectrum width, and the coefficient of $\eta$ is independent of both.
\end{proof}

\sub{Drawing the nested samples from the data}
The decoder simulates the nested samples from the available observations as follows. Draw counts of the pilot set, the non-retained pilot erasures and the retained pilot erasures from the multinomial law with $N=n^2$ trials and category probabilities $\beta$, $(1-\theta)p_0$, $\theta p_0$. The enlarged observation set is the pilot set together with the non-retained pilot erasures. If the enlarged observation count exceeds the available count $|\Omega|$, declare failure; this event has vanishing probability by strict slack, since $\beta+(1-\theta)p_0=1-\theta p_0<b$. Otherwise take a uniform ordered sample of that many available positions, and use its first pilot-count positions for $\Omega_0$. By symmetry of the available set, this couples to the two independent-stage masks before the overflow check. Extra observations can only shrink the feasible space with $A$ held fixed. The proof variables $G$, $S$, $B$ and $\Delta$ are never computed by the algorithm.

\begin{lemma}\label{lem:dim-growth}
On the events of Lemmas~\ref{lem:dim-gap} and~\ref{lem:dim-delta}, for every $H$ vanishing on all observations,
\[
\|X+H\|_*-\langle A,X+H\rangle-\bigl(\|X\|_*-\langle A,X\rangle\bigr)\ge\frac{\sqrt g}2\,\|H\|_F .
\]
In particular $X$ is the unique minimizer of $\|Y\|_*-\langle A,Y\rangle$ subject to $P_\Omega Y=P_\Omega X$.
\end{lemma}

\begin{proof}
By convexity and Lemma~\ref{lem:thr-subgrad}, the objective increase is at least the directional derivative $\langle S-A,H\rangle+\|BH\|_*$. The matrix $H$ is supported on the actual erasures, which lie in the retained set under the coupling of the nested samples described above. There $S-A+\Delta$ vanishes, so $\langle S-A,H\rangle=-\langle\Delta,H\rangle=-\langle\Delta,BH\rangle\ge-\|\Delta\|\,\|BH\|_*$. Hence the increase is at least
\[
(1-\|\Delta\|)\,\|BH\|_*\ge\frac12\|BH\|_F\ge\frac{\sqrt g}2\|H\|_F .
\]
The last inequality uses the pilot gap, since $H$ is supported on a subset of the pilot erasures: $\|BH\|_F^2=\langle H,BH\rangle\ge g\|H\|_F^2$. This proves sharp growth and uniqueness for the computed tilt.
\end{proof}

\subsection{Design constants and the order of choices}\label{lem:dim-sec-design}

The following explicit choices suffice; they exclude any lower bound on the admissible spectral width. Recall $q=(1-a)^2=c^2$ in the notation of Section~\ref{sec:geometry}, and $1-q=a(2-a)$. Put
\[
\beta=\frac{b+a(2-a)}2,\qquad p_0=1-\beta,\qquad\theta=\frac12\Bigl[1+\frac{1-b}{p_0}\Bigr],\qquad p'=\frac{p_0+q}2,
\]
and
\[
g=\frac12\Bigl(\sqrt{q(1-p')}-\sqrt{p'(1-q)}\Bigr)^2,\qquad\eta=\frac{(1-\theta)\sqrt{p_0g}}{32}.
\]
Then $1-b<\theta p_0<p_0<p'<q$. The lower edge $b_-(p',q)$ at density $p'$ (Lemma~\ref{lem:geom-gap}) is twice $g$, and by interlacing the pilot gap exceeds $g$ with probability tending to one.
The leading conditional mean bound of Lemma~\ref{lem:dim-delta} is $2\sqrt{\pi/2}/32<1/4$. Use the filter of Section~\ref{lem:dim-sec-pilot} with its stated coefficients, and take as output $A=A_i$ for the first $i$ with
\[
v_i\bigl[(1-a)^{-2}-1\bigr]<\eta^2/16 .
\]
This suffices because $\rho_i>(1-a)^2$ by Lemma~\ref{lem:dim-scalar}, so the flat limiting squared error $v_i(1/\rho_i-1)$ is below $\eta^2/16$. The geometric multiplier bound of Lemma~\ref{lem:dim-pilot} proves finite termination. Perturbation continuity, Lemma~\ref{lem:dim-interval}, gives a positive width $d$ without the algorithm ever needing to know it. These constants can make the algorithm impractical.

The order of choices is: first the thinning $\theta$ and the gap $g$, then $\eta$, then the finite depth, and last the spectrum width $d$. The unknown frames and polar factor enter only the proof.

\subsection{Algorithmic interpretation}\label{lem:dim-sec-alg}

\begin{lemma}\label{lem:dim-alg}
On the events of Lemmas~\ref{lem:dim-gap}--\ref{lem:dim-growth}, the convex program of Lemma~\ref{lem:dim-growth} can be solved to Frobenius accuracy $0<\eps<1$ with $O_{a,b}(n\log(2\sqrt n/\eps))$ singular value decompositions in real arithmetic.
\end{lemma}

\begin{proof}
Given $A$, start with the zero-filled observations. The initial Frobenius error is at most $2\sqrt n$. On the high-probability operator bound for $A$, every feasible-space subgradient has Frobenius norm at most $L_0=C\sqrt n$, for a fixed known upper bound $C$; alternatively use $L_0=\sqrt n+\|A\|_F$. A subgradient is obtained by subtracting $A$ from a polar subgradient and zeroing the observed positions. With known radius $\tau$ and growth lower bound $\mu=\sqrt g/2$, run projected subgradient descent for $T_0=\lceil(4L_0/\mu)^2\rceil$ steps of size $\tau/(L_0\sqrt{T_0})$, keeping the point with smallest objective among the $T_0$ input iterates. Squared-distance telescoping bounds its objective gap by $\tau L_0/\sqrt{T_0}\le\mu\tau/4$, hence its distance to $X$ by $\tau/4$. Halve $\tau$ and repeat until the desired tolerance. The algorithm uses $O_{a,b}(n\log(2\sqrt n/\eps))$ singular value decompositions for $0<\eps<1$ on this event. One can cap $T_0$ at $n^2$ for a polynomial worst-case budget, since the high-probability bound is eventually smaller. All constants are fixed for each $a$ and $b$. The gap lower bound is available from the spectral edge formula.
\end{proof}

This is a real-arithmetic statement with fixed design parameters, not a finite-precision bit guarantee. The exact target is the unique minimizer, while finite iteration supplies the requested accuracy. No assertion of exact finite-bit output for a continuous target is intended. Since $2\sqrt n\le n$ for $n\ge4$, the bound is $O(n\log(n/\eps))$ as stated in Theorem~\ref{thm:dimension}.

\subsection{Optimality of the dimension count}\label{lem:dim-sec-lower}

\begin{lemma}\label{lem:dim-lower}
Suppose the limiting $b<a(2-a)$. Fix an interval $[s_-,s_+]$ of positive width in $(0,\infty)$. No measurable decoder, possibly using an auxiliary random seed, recovers $X$ exactly with probability tending to one for every preselected spectrum with entries in $[s_-,s_+]$.
\end{lemma}

\begin{proof}
Put $\delta_n=k(2n-k)$, the dimension of the smooth manifold of $n\times n$ matrices of rank $k$. The observed count is below $\delta_n$ with probability tending to one. Put any smooth probability density on a smaller open set of strictly ordered, distinct positive singular values in the allowed interval, independently of the frames. This gives an absolutely continuous law on an open subset of the $\delta_n$-dimensional smooth rank-$k$ manifold. In local SVD coordinates the only residual ambiguity for distinct ordered singular values is finite simultaneous signing. The full rank of the differential follows by solving the two-by-two skew equations for each pair of unequal singular values, and using the nonzero singular values on the complementary blocks.

For any fixed mask with fewer than $\delta_n$ entries, the analytic coordinate restriction has locally constant rank almost everywhere. In each connected analytic chart a maximal nonzero minor vanishes only on a null set, and the zero-rank case is immediate. In constant-rank coordinates the data are independent of at least one local coordinate. Fubini's theorem implies that every measurable decoder recovers the truth exactly only on a set of measure zero there, also after conditioning on any auxiliary random seed. This proves impossibility under the smooth prior: the success probability averaged over the prior is at most $\PP(|\Omega|\ge\delta_n)\to0$. Hence for each $n$ some spectrum in the interval has success probability at most $\PP(|\Omega|\ge\delta_n)$, and along the sequence of these spectra the decoder fails with probability tending to one.
\end{proof}

This argument has no such implication for a single known repeated spectrum, and it gives no minimax lower bound on approximate error.

\subsection{\texorpdfstring{Proofs of Theorem~\ref{thm:dimension} and Corollary~\ref{cor:separation}}{Proofs of Theorem 4 and Corollary 5}}

\begin{proof}[Proof of Theorem~\ref{thm:dimension}]
Divide the data by the known scale $s$. Fix the constants of Section~\ref{lem:dim-sec-design} in the stated order. By Lemma~\ref{lem:dim-gap} the pilot gap $g$ holds with probability tending to one, since $p_0<(1-a)^2$. With the stated $\eta$, Lemma~\ref{lem:dim-pilot} gives a finite pilot length at which the flat limiting error is below $\eta/4$, and Lemma~\ref{lem:dim-interval} gives $d=d(a,b)>0$ such that $|S-A|_2\le\eta$ with probability tending to one for every spectrum with $\sigma_i/s\in[1-d,1+d]$. Lemma~\ref{lem:dim-delta} then gives $\|\Delta\|\le1/2$, after the nested samples are drawn from the data as described in Section~\ref{lem:dim-sec-cert}, whose overflow event has vanishing probability. Lemma~\ref{lem:dim-growth} gives uniqueness and growth with $\mu=\sqrt g/2$; the growth inequality is unchanged by the scaling, since both of its sides are homogeneous of degree one in $(X,H)$. The matrix $A$ is computed by a fixed number of degree-five matrix polynomial steps, and Lemma~\ref{lem:dim-alg} gives the algorithmic bound. The converse is Lemma~\ref{lem:dim-lower}. No uniformity as $b$ approaches $a(2-a)$ is claimed.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:separation}]
Let $a(2-a)<b<b_1(a)$, and take distinct positive singular values with $\sigma_i/s\in[1-d,1+d]$, with $d=d(a,b)$ from Theorem~\ref{thm:dimension}. By Theorem~\ref{thm:dimension}, with probability tending to one the procedure recovers $X$. Distinct positive singular values have largest multiplicity one, which is $o(n)$, so Theorem~\ref{thm:allnorms} gives, with probability tending to one, a completion strictly smaller than $X$ in every orthogonally invariant norm. Both events hold together with probability tending to one.
\end{proof}

Three bounds should be kept separate. Exact uniqueness is an optimizer statement. The subgradient method has polynomial iteration complexity to a specified accuracy in real arithmetic with singular value decompositions. Dimension below the threshold rules out universal exact recovery over a positive-width interval via a smooth prior. No finite-precision implementation, positive minimax lower bound for relative error or useful finite sample size is proved. The objective $\|Y\|_*-\langle A,Y\rangle$ is convex but depends on the observations, which distinguishes it from an orthogonally invariant norm. The admissible spectra include arbitrarily split spectra with distinct positive singular values in the interval, and the width $d(a,b)$ is not uniform as $b$ decreases to $a(2-a)$.

\section*{Formal verification}
The release repository contains a Lean~4 formalization with Mathlib (directory \texttt{lean/}). Its build compiles every Lean file in it, contains no unproved statement, and every formal proof uses only Lean's standard axioms. Table~\ref{tab:lean} lists its coverage; the repository's README names the formal declarations.

\begin{center}\small\inlinetable
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{>{\raggedright}p{.3\textwidth}>{\raggedright}p{.27\textwidth}>{\raggedright\arraybackslash}p{.33\textwidth}}
\hline
Result & Proof in the paper & Formalized in Lean~4\\
\hline
Theorem~\ref{thm:threshold} & yes; success above the threshold is conditional on Blanchi's Theorem~7.1 & partial: Lemma~\ref{lem:thr-unique}, the deterministic step of success above the threshold\\
Theorem~\ref{thm:certificate} & yes; the upper bound on the certificate norm is conditional on Blanchi's Theorem~7.1, and the lower bound and the divergence for $b\le a(2-a)$ are not & no\\
Theorem~\ref{thm:allnorms} & yes & no\\
Theorem~\ref{thm:dimension} and Corollary~\ref{cor:separation} & yes, conditional on Blanchi's Theorem~7.1; the converse below $a(2-a)$ is unconditional & partial: Lemmas~\ref{lem:dim-scalar} and~\ref{lem:dim-growth}, the scalar steps of Lemmas~\ref{lem:dim-moments}, \ref{lem:dim-filter} and~\ref{lem:dim-pilot}, and finite termination of the pilot iteration\\
Lemma~\ref{lem:thr-subgrad} & yes & partial: the lower bound $\|X+H\|_*\ge\|X\|_*+\langle S,H\rangle+\|BH\|_*$ for every $H$\\
Lemma~\ref{lem:thr-unique} & yes & yes\\
Lemmas~\ref{lem:dim-moments} and~\ref{lem:dim-filter} & yes & partial: their scalar identities and inequalities\\
Lemma~\ref{lem:dim-scalar} & yes & yes\\
Lemma~\ref{lem:dim-pilot} & yes & partial: its bounds on the variance recursion\\
Lemma~\ref{lem:dim-growth} & yes & yes, assuming the erased cells lie among the retained pilot erasures, as the coupling of Section~\ref{lem:dim-sec-cert} arranges\\
Lemmas~\ref{lem:geom-gap} and~\ref{lem:dim-gap} & yes, conditional on Blanchi's Theorem~7.1 & no\\
Propositions~\ref{prop:paths-comparison} and~\ref{prop:repair-thinning}; Lemmas~\ref{lem:paths-index}, \ref{lem:paths-triple}, \ref{lem:paths-orthonormal}--\ref{lem:paths-coupling}, \ref{lem:geom-bc}--\ref{lem:geom-transfer}, \ref{lem:geom-poly}, \ref{lem:geom-exact}, \ref{lem:repair-moments}--\ref{lem:repair-variance}, \ref{lem:thr-fail}, \ref{lem:thr-witness}--\ref{lem:thr-kyfan}, \ref{lem:dim-bare}, \ref{lem:dim-interval}, \ref{lem:dim-delta}, \ref{lem:dim-alg} and~\ref{lem:dim-lower} & yes & no\\
\hline
\end{tabular}
\caption{Coverage of the Lean formalization.}\label{tab:lean}
\end{center}

The formal proofs check Lemmas~\ref{lem:thr-unique} and~\ref{lem:dim-scalar}; Lemma~\ref{lem:dim-growth} for every matrix, erased set and tilt, assuming the events of Lemmas~\ref{lem:dim-gap} and~\ref{lem:dim-delta} and that the erased cells lie among the retained pilot erasures; the lower bound of Lemma~\ref{lem:thr-subgrad}; the scalar identities and inequalities of Lemmas~\ref{lem:dim-moments}, \ref{lem:dim-filter} and~\ref{lem:dim-pilot}; and the finite termination of the pilot iteration. The gap hypothesis is stated as the quadratic-form bound $\langle H,BH\rangle\ge g\|H\|_F^2$ for $H$ supported on the erased cells (on the pilot erasures, for Lemma~\ref{lem:dim-growth}), which is equivalent to the eigenvalue bound, and $\cnorm<1$ as the existence of a normal $Z$ with $\|Z\|<1$ such that $S+Z$ vanishes on the erased cells. The interpolating matrices of Section~\ref{lem:dim-sec-cert} are shown to exist on the gap event, but their formula and bounds are not formalized. Google DeepMind's public formal-papers repository (\url{https://github.com/google-deepmind/formal-papers}, first committed on 4 December 2026) already formalizes the subdifferential of the nuclear norm, the first statement of Lemma~\ref{lem:thr-subgrad}, and Lemma~\ref{lem:thr-unique} with injectivity of $B$ on erased matrices in place of the gap bound, to which it is equivalent; the formalization here was written without it. The rest is mostly probability and asymptotic analysis; formalizing it was outside the budget for this release.

\section*{Role of AI}
AI assisted the derivations, the computer verification, the literature search and the exposition under the author's direction. Process-separated AI reviews checked the proofs and certificates; they are not independent expert peer review, and no independent human expert has examined the proofs. The release repository records the sources, the reviews and their dispositions.

\setlength{\itemsep}{2pt}\raggedright

\end{document}